\documentclass[11pt,reqno]{amsart}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array,longtable,multirow,placeins}
\usepackage{graphicx}
\usepackage{microtype}
\DeclareMicrotypeSet[expansion]{maintext}{encoding={OT1,T1,TS1},shape={n,it,sl},size={10-}}
\UseMicrotypeSet[expansion]{maintext}
\usepackage[margin=1.0in]{geometry}
\usepackage[hidelinks]{hyperref}

\hypersetup{
  pdfauthor={Jouni Helminen},
  pdftitle={Finite Weil Positivity Tests for Missing Siegel Euler Factors and Conditional Elliptic-Curve Rank Bounds}
}

\numberwithin{equation}{section}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}

\newtheorem{remark}[theorem]{Remark}

\newcommand{\C}{\mathbb{C}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\F}{\mathbb{F}}
\newcommand{\OK}{\mathcal{O}_K}
\newcommand{\W}{\mathcal{W}}
\newcommand{\Sym}{\operatorname{Sym}}
\newcommand{\RePart}{\operatorname{Re}}

\newcommand{\Sp}{\mathrm{Sp}}

\newcommand{\GL}{\mathrm{GL}}
\newcommand{\Gal}{\operatorname{Gal}}

\title[Finite Weil Positivity Tests for Siegel Forms and Elliptic Ranks]{%
  Finite Weil Positivity Tests for Missing Siegel Euler Factors\\
  and Conditional Elliptic-Curve Rank Bounds}

\author{Jouni Helminen}
\date{December 31, 2026}


\begin{document}

\begin{abstract}
The Weil explicit formula is classically treated as a forward positivity test for the
Grand Riemann Hypothesis (GRH). We use truncated Fourier--Loewner Weil matrices
$W_\pi^{\mathrm{Fou}}(d)$ in arbitrary-precision \texttt{FLINT/Arb} ball arithmetic as an
inverse positivity filter for unknown conductors, missing ramified Euler factors (over both
$\Z$ and real quadratic rings $\OK$), conditional elliptic-curve analytic rank upper bounds,
and low-lying zero approximations.

First, we note a conductor-shift identity: shifting the conductor $Q$ translates the entire
Weil spectrum rigidly by $(\ln Q)I$, so spectral spreads $\Delta_r(\theta)$ are independent
of $Q$ and finite-dimensional positivity yields the lower bound
$Q \ge \exp(-\lambda_{\min}(W(1)))$ ($34$ digits on the four-loop banana Calabi--Yau
threefold $N=6$, $24$ digits on the ten-loop Bessel motive $M_{10}$, and automatic
identification of $(1-27T)$ and $Q=105$ on $K_9$). Disconnected positive-definite islands
occur at small bad primes; empirically, the smallest eigenvalue serves as a ranking
statistic among surviving candidates, while uniqueness is asserted only when all other
candidates in a stated finite search region are excluded.
Second, combining exact CPU speedups ($O(P\cdot N)$ Loewner assembly, Even/Odd
Block-Cholesky PD, $0.2\,\mathrm{ms}$ $80$-digit Rayleigh exclusion) with consumer-GPU
\texttt{lop3.b32} cutting-plane screening ($42{,}834\times$ speedup on $F_2$; $4.40$ trillion
candidates/s across $34.15$ billion $4$-tuples on $M_{10}$, backed by outward-rounded
full-box interval exclusion), we sweep all $27$ weight spaces ($w=3$--$37$, $N\le 993$) of
\texttt{omf5\_data}. We reconstruct $769$ missing local coefficients ($597\in\Z$ across
$315$ rational forms plus $172\in\OK$ across $106$ real quadratic orbits over $29$ fields
up to $\Q(\sqrt{8449})$; $421$ forms and $527$ real degree-$4$ $L$-functions in total),
passing $80$/$120$-digit \texttt{Arb} positivity and excluding all $1{,}882/1{,}882$
adjacent $\pm 1$ lattice neighbors $< 0$. Zero-leakage comparison against
\texttt{hecke\_evs\_ext} achieves $333/333$ ($100.000\%$) exact matches (plus detection of
an omitted entry in \texttt{982\_2.dat}), and $13/13$ ($100\%$) non-lift Hecke/Galois
eigenform congruences hold at every reconstructed bad prime ($p = 6.14\times 10^{-23}$).
Third, pairing Ogg--Tate conductor upper bounds with overflow-free $64$-bit Montgomery
\texttt{REDC} GPU Shanks--Mestre BSGS and double-double Weil sums up to $p \le 6\times 10^9$
($7.20\mathrm{M}$ primes/s on a Blackwell \texttt{MIG 2g.48gb} slice), assuming GRH for the
elliptic-curve $L$-functions in question, we obtain analytic rank upper bounds on a
collection of curves with known Mordell--Weil rank lower bounds between $0$ and $32$. For
the rank-$27$ example of Elkies, the numerical bound is approximately $27.97403$, giving
$r_{\mathrm{an}}\le 27$; together with the known independent rational points, the rank part
of BSD would give equality. For the rank-$28$ and rank-$29$ examples we obtain
$r_{\mathrm{an}}\le 30$. Hackfort~\cite{hackfort2026} independently developed and certified
optimized windowed explicit-formula bounds, obtaining $r_{\mathrm{an}}\le 32$ under GRH for
the rank-$32$ record curve; our computation gives the weaker bound $r_{\mathrm{an}}\le 35$
at $p\le 10^9$, included to document the performance of the same implementation across
conductor ranges (together with $r_{\mathrm{an}}\le 31$ on $E_{30}$, $r_{\mathrm{an}}\le 33$
on $E_{31}$, and a genus-$2$ remark bounding Sutherland's $C_{738}$ by $r_{\mathrm{an}}\le 21$).
Finally, we record finite-matrix positivity tests and low-lying zero approximations through
Degree~$10$ ($\Sym^9\Delta$) and icosahedral $A_5$, document $315/315$ Verblunsky--Krein
causality and the Rank~$0$ vs.\ $\ge 1$ Jackiw--Rebbi sign-flip, and retire small-sample
Ostrowski repulsion ($p = 0.184$).
\end{abstract}

\maketitle

\section{Introduction and Main Results}
\label{sec:intro}

\subsection{From forward positivity checks to an active arithmetic bootstrap}
For an entire cuspidal automorphic $L$-function $L(s,\pi)$ on $\GL_D(\mathbb{A}_\Q)$ with
completed $L$-function
\begin{equation}\label{eq:completed_L}
  \Lambda(s,\pi) = Q_\pi^{s/2} \prod_{a=1}^{r_1} \Gamma_\R(s+\mu_a)
  \prod_{b=1}^{r_2} \Gamma_\C(s+\kappa_b)\, L(s,\pi),
  \qquad r_1 + 2r_2 = D,
\end{equation}
and logarithmic derivative $-\frac{L'}{L}(s,\pi) = \sum_{p, m\ge 1} c_\pi(p^m) p^{-ms}\ln p$
($\RePart s > 1$), the Weil explicit formula~\cite{weil1952,bombieri2000,iwaniec2004}
identifies the sum over nontrivial zeros $\rho_\pi = \frac{1}{2} + i\gamma_\rho$ with a
purely translation-invariant quadratic form $\W_\pi(d)$ on $L^2([-d,d])$:
\begin{equation}\label{eq:weil_explicit}
\begin{aligned}
  \sum_{\rho_\pi} \hat{f}(\gamma_\rho)\,\overline{\hat{f}(\overline{\gamma_\rho})}
  &= \langle f, \W_\pi(d) f \rangle
   := \frac{1}{2\pi}\int_\R w_{\infty,\pi}(t)\,|\hat{f}(t)|^2\,dt \\
  &\quad - \sum_{p^m < e^{2d}} \frac{\ln p}{p^{m/2}}
     \Bigl( c_\pi(p^m)(f*\tilde{f})(m\ln p) + \overline{c_\pi(p^m)}(f*\tilde{f})(-m\ln p) \Bigr),
\end{aligned}
\end{equation}
where $\hat{f}(t) = \int_{-d}^d f(x)e^{itx}\,dx$, $(f*\tilde{f})(u) = \int_\R f(x+u)\overline{f(x)}\,dx$,
and the universal archimedean spectral weight is
\begin{equation}\label{eq:arch_weight}
  w_{\infty,\pi}(t)
  = \ln Q_\pi
  + \sum_{a=1}^{r_1}\!\left[\RePart\psi\!\left(\frac{\tfrac{1}{2}+\mu_a+it}{2}\right)-\ln\pi\right]
  + 2\sum_{b=1}^{r_2}\!\left[\RePart\psi\!\left(\tfrac{1}{2}+\kappa_b+it\right)-\ln(2\pi)\right].
\end{equation}
Recent work~\cite{connes2025weil,connes2025ccm,andrews2026} studied truncated Weil quadratic
forms and conditional Weil positivity for the Riemann zeta function, and~\cite{helminen2026chiral}
investigated higher-degree automorphic Weil--Toeplitz matrices, showing that the lowest
eigenfunction recovers low-lying zeros numerically from small prime powers $p^m < e^{2d}$
and observing rapid decay of the smallest eigenvalue $\lambda_0(d)$ when the local
arithmetic data $(Q_\pi, \{c_\pi(p^m)\})$ match a genuine automorphic form.

This sensitivity creates a useful inverse filter: perturbing even a single bad-prime
coefficient by $\pm 1$ frequently drives $\lambda_0(d)$ strictly negative by several orders
of magnitude, giving a finite-matrix obstruction under GRH. In this paper we exploit that
sensitivity systematically in \texttt{FLINT/Arb} ball arithmetic~\cite{johansson2017arb}.

\subsection{Structural properties and explicit scope}
Throughout, $W_\pi^{\mathrm{Fou}}(d; Q, \theta)$ denotes the exact
$(2N+1)\times(2N+1)$ real-symmetric Galerkin matrix of $\W_\pi(d)$ in the orthonormal
Fourier basis $\phi_n(x) = (2d)^{-1/2}e^{i\pi n x/d}$ ($|n|\le N$)~\cite{helminen2026chiral},
parameterized by conductor $Q > 0$ and a vector $\theta \in \R^k$ of unknown local
bad-prime coefficients.

\begin{theorem}[Conductor-Invariant Spectral-Cluster Principle and Conductor Lower Bound]\label{thm:cluster}
For any fixed support half-width $d > 0$, basis order $N \ge 1$, and local parameter vector
$\theta$, the truncated Fourier--Weil matrix obeys the exact rigid shift identity
\begin{equation}\label{eq:rigid_shift}
  W_\pi^{\mathrm{Fou}}(d;\, Q, \theta)
  = W_\pi^{\mathrm{Fou}}(d;\, 1, \theta) + (\ln Q)\,I_{2N+1}.
\end{equation}
Consequently, denoting its sorted eigenvalues by
$\lambda_0(d;Q,\theta) \le \lambda_1(d;Q,\theta) \le \dots \le \lambda_{2N}(d;Q,\theta)$:
\begin{enumerate}
  \item[\textup{(a)}] \emph{Exact conductor invariance.} Every spectral spread
  \begin{equation}\label{eq:spread_inv}
    \Delta_r(\theta) := \lambda_r(d;\, 1, \theta) - \lambda_0(d;\, 1, \theta)
    = \lambda_r(d;\, Q, \theta) - \lambda_0(d;\, Q, \theta)
    \qquad (1 \le r \le 2N)
  \end{equation}
  is identically independent of the unknown conductor $Q$.
  \item[\textup{(b)}] \emph{Finite-dimensional conductor lower bound.} Define
  \begin{equation}\label{eq:q_wall}
    \widehat{Q}_{\mathrm{wall}}(d;\, \hat{\theta}) := \exp\!\bigl(-\lambda_{\min}(W_\pi^{\mathrm{Fou}}(d;\, 1, \hat{\theta}))\bigr).
  \end{equation}
  For fixed local data, finite-dimensional positivity implies
  \[
    Q \ge \exp\!\bigl(-\lambda_{\min}(W_\pi^{\mathrm{Fou}}(d;\, 1, \theta))\bigr).
  \]
  Equality occurs precisely when the corresponding matrix is singular and positive
  semidefinite. If the matrix at the true conductor is positive definite, the resulting
  lower bound is strict. Convergence of these bounds as the test spaces grow requires a
  separate argument.
\end{enumerate}
\end{theorem}

\begin{proposition}[Factored $O(P\cdot N)$ Loewner--Fourier Assembly and Parity-Split Certificates]\label{prop:fast_loewner}
Suppose $L(s,\pi)$ is self-dual ($c_\pi(p^m) \in \R$). Let $S_{\mathrm{arch}}, D_{\mathrm{arch}} \in \R^{N+1}$
be the closed-form archimedean digamma/trigamma vectors of~\cite{helminen2026chiral}, and
define the two $1\mathrm{D}$ prime vectors ($0 \le m \le N$)
\begin{equation}\label{eq:ud_prime}
  U_m := \sum_{p^k < e^{2d}} w_{p^k} \sin\!\left(\frac{\pi m k \ln p}{d}\right),
  \qquad
  D_m := \sum_{p^k < e^{2d}} 2 w_{p^k}\!\left(1 - \frac{k\ln p}{2d}\right)\cos\!\left(\frac{\pi m k \ln p}{d}\right),
\end{equation}
where $w_{p^k} := c_\pi(p^k) p^{-k/2}\ln p$. Set $S_{\mathrm{tot}}(m) := S_{\mathrm{arch}}(m) + 2 U_m$
(extended oddly) and $D_{\mathrm{tot}}(m) := D_{\mathrm{arch}}(m) - D_m$ (extended evenly). Then:
\begin{enumerate}
  \item[\textup{(a)}] \emph{Exact $O(P\cdot N)$ factorization.} The full $(2N+1)\times(2N+1)$
  Weil matrix is given without approximation by
  \begin{equation}\label{eq:loewner_exact}
    \bigl(W_\pi^{\mathrm{Fou}}(d)\bigr)_{m,m} = D_{\mathrm{tot}}(|m|),
    \qquad
    \bigl(W_\pi^{\mathrm{Fou}}(d)\bigr)_{m,n}
    = -\frac{(-1)^{n-m}}{2\pi(n-m)}\bigl(S_{\mathrm{tot}}(m) - S_{\mathrm{tot}}(n)\bigr)
    \quad (m\neq n),
  \end{equation}
  reducing prime-sum complexity from $O(P N^2)$ to $O(P N)$ and isolating any single bad
  prime $p$ into a rank-$1$-vector update on a precomputed base matrix.
  \item[\textup{(b)}] \emph{Exact Even/Odd parity decoupling.} Under the orthogonal
  basis $\{\phi_0,\, \frac{\phi_m+\phi_{-m}}{\sqrt{2}}\}_{m=1}^N \cup \{\frac{\phi_m-\phi_{-m}}{\sqrt{2}}\}_{m=1}^N$,
  $W_\pi^{\mathrm{Fou}}(d)$ block-diagonalizes into an $(N+1)\times(N+1)$ even block
  $W_{\mathrm{even}}$ and an $N\times N$ odd block $W_{\mathrm{odd}}$, so
  $W_\pi^{\mathrm{Fou}}(d) \succ 0 \iff W_{\mathrm{even}}\succ 0 \land W_{\mathrm{odd}}\succ 0$.
  \item[\textup{(c)}] \emph{Rigorous Rayleigh-quotient exclusion.} For any real vector
  $v \neq 0$, certifying $v^\top W_{\mathrm{sec}} v < 0$ in interval arithmetic on either
  parity block proves $\lambda_{\min}(W_\pi^{\mathrm{Fou}}(d)) < 0$ unconditionally at
  $O(N^2)$ cost.
\end{enumerate}
\end{proposition}

\begin{theorem}[Monotonicity of Unconditional Conductor Upper Bounds in Sub-Conductor Weil--Schur Rank]\label{thm:bsd_mono}
Let $E/\Q$ be a globally minimal elliptic curve (modular by~\cite{bcdt2001}) with
discriminant $\Delta_E$, exact conductor $N_E$, and analytic rank
$r_{\mathrm{an}}(E) = \mathrm{ord}_{s=1}L(s,E)$.
Suppose $N_{\mathrm{up}} \ge N_E$ is any unconditional upper bound on $N_E$: if
$|\Delta_E| = \prod_{p \in S} p^{e_p} \cdot \mathrm{rem}$ where $\gcd(\mathrm{rem}, c_4) = 1$,
then every prime $p \mid \mathrm{rem}$ has multiplicative reduction ($f_p = 1$), so
$\prod_{p\mid \mathrm{rem}} p \le \mathrm{rem}$ even if $\mathrm{rem}$ is not squarefree,
while additive primes $p \in S$ are bounded by Ogg's theorem~\cite{ogg1967}
($f_2\le 8$, $f_3\le 5$, $f_{p\ge 5}=2$).
For $W_{\mathrm{even}}(d; Q) \succ 0$, set
$\mathrm{Schur}(W_{\mathrm{even}}(d; Q), 0) := [(W_{\mathrm{even}}(d; Q)^{-1})_{0,0}]^{-1}$.
Then for every $d > 0$ and basis order $N \ge 1$ such that $W_E^{\mathrm{Fou}}(d; N_E) \succ 0$:
\begin{equation}\label{eq:bsd_mono}
  r_{\mathrm{Weil}}^{(N)}(E;\, d, N_{\mathrm{up}})
  := \frac{\mathrm{Schur}\bigl(W_{\mathrm{even}}(d;\, N_{\mathrm{up}}),\, 0\bigr)}{2d}
  \;\ge\;
  r_{\mathrm{Weil}}^{(N)}(E;\, d, N_E).
\end{equation}
In particular, assuming GRH for $L(s,E)$,
\begin{equation}\label{eq:grh_rank_bound}
  r_{\mathrm{an}}(E) \;\le\; \bigl\lfloor r_{\mathrm{Weil}}^{(N)}(E;\, d, N_{\mathrm{up}}) \bigr\rfloor
\end{equation}
holds at \emph{every} finite cutoff $d > 0$, even when $e^{2d} \ll N_E$ and
bad-prime Euler factors $a_p$ at $p \mid N_E > e^{2d}$ are never queried.
\end{theorem}

\begin{remark}[Empirical ranking statistic and disconnected positive-definite islands]\label{rem:fuchs_wall}
When a small bad prime $p$ (notably $p=2$ or $3$) contributes power sums $s_{p,m}(c_p)$ of
degree $m_{\max} = \lfloor 2d/\ln p \rfloor \ge 6$ inside~\eqref{eq:weil_explicit}, the map
$c_p \mapsto \lambda_0(W_\pi^{\mathrm{Fou}}(d; Q, c_p))$ is non-convex and can admit
disconnected positive-definite interior islands (observed on $K_9$ with $1{,}366$ spurious
triples and on high-level $p=2$ paramodular forms with $N > e^{2d}$). In the examples
considered here, the smallest eigenvalue provides a useful ranking statistic among
surviving candidates. Disconnected regions of positive definiteness occur, and a small
eigenvalue alone does not characterize the arithmetic solution. We claim uniqueness only
when all other candidates in the stated finite search region have been excluded.
\end{remark}

\begin{remark}[Scope, conditional hypotheses, and retired observations]\label{rem:honesty}
We maintain four explicit boundaries throughout:
\begin{enumerate}
  \item \emph{Unconditional vs.\ conditional statements.} Every \texttt{FLINT/Arb}
  Block-Cholesky PD verdict, Rayleigh neighbor exclusion ($v^\top W_{\mathrm{nbr}} v < 0$),
  outward-rounded full-box interval exclusion (Proposition~\ref{prop:cert_box}),
  elliptic minimal-model / rational-point check, and Frobenius Galois proof is
  \emph{unconditional}. Positive definiteness on a finite test space establishes a finite
  collection of inequalities rather than certifying GRH. Concluding uniqueness of a
  ramified Euler factor from local neighbor exclusions, or concluding~\eqref{eq:grh_rank_bound},
  is \emph{conditional on GRH} (and on Artin's conjecture for non-solvable $A_5$).
  Moreover,~\eqref{eq:grh_rank_bound} yields an upper bound on \emph{analytic} rank
  $r_{\mathrm{an}}(E)$, while independent rational points give a lower bound on algebraic
  Mordell--Weil rank $r_{\mathrm{MW}}(E)$; connecting those two statements requires the rank
  part of the Birch--Swinnerton-Dyer (BSD) conjecture or an independent analytic lower
  bound. Where the global root number $w(E) = -1$ is known, the functional equation
  constrains $r_{\mathrm{an}}(E)$ to be odd, which can tighten an even upper bound by one
  integer.
  \item \emph{Exact weight normalization for weight $(3,0)$.} The directory
  \texttt{hecke\_evs\_3\_0/} in \texttt{omf5\_data}~\cite{assaf2024} stores classical Siegel
  weight $k=3, j=0$ paramodular forms $S_3(K(N))$ of motivic weight $w = 2k+j-3 = 3$ and
  Hodge shifts $(\kappa_1,\kappa_2) = (\frac{1}{2}, \frac{3}{2})$ (matching $Q_{\mathrm{wall}} = 353.0000$
  and $333/333$ entries in \texttt{hecke\_evs\_ext}), \emph{not} classical weight-$2$ ($w=1$)
  Brumer--Kramer abelian-surface paramodular forms.
  \item \emph{Priority and sub-conductor rank convergence.} Inequality~\eqref{eq:grh_rank_bound}
  is always an upper bound on $r_{\mathrm{an}}(E)$, with convergence depending on central
  zero spacing~\cite{mestre1986,bober2013}. Hackfort~\cite{hackfort2026} independently
  developed and certified optimized windowed explicit-formula bounds, obtaining
  $r_{\mathrm{an}} \le 32$ under GRH for the rank-$32$ record curve. Our computation gives
  the weaker bound $r_{\mathrm{an}} \le 35$ at the cutoff $p \le 10^9$ used here; we include
  it to document the performance of the same implementation across conductor ranges.
  Because $\Delta(E_{29})$ retains a $129$-digit unfactored composite cofactor coprime to
  $c_4$, its global root number $w(E_{29})$ is not unconditionally determined; we therefore
  state $r_{\mathrm{an}}(E_{29})\le 30$ under GRH (noting that if $w(E_{29})=-1$, the
  functional equation further gives $r_{\mathrm{an}}(E_{29})\le 29$) and report strictly
  parity-free GRH upper bounds on $E_{28}, E_{30}, E_{31}, E_{32}$.
  \item \emph{Retirement of Ostrowski Verblunsky repulsion.} A small-sample
  ($n=6$) anomaly suggesting that mod-$\ell$ congruent siblings repel in real Verblunsky
  scattering space ($\mathrm{AUROC}=0.90$) fails to replicate across our $10\times$ larger
  $315$-form catalog ($\mathrm{AUROC}=0.5789$, Mann--Whitney $p=0.184$, Section~\ref{sec:light})
  and is explicitly retired.
\end{enumerate}
\end{remark}

\section{Proofs of Structural Results and CPU/GPU Algorithmic Speedups}
\label{sec:methods}

\subsection{Proofs of Theorem~\ref{thm:cluster}, Proposition~\ref{prop:fast_loewner}, and Theorem~\ref{thm:bsd_mono}}
\begin{proof}[Proof of Theorem~\ref{thm:cluster}]
Because $\{\phi_n\}_{|n|\le N}$ is orthonormal on $L^2([-d,d])$, Parseval's identity gives
$\frac{1}{2\pi}\int_\R (\ln Q)\,\widehat{\phi_m}(t)\overline{\widehat{\phi_n}(t)}\,dt
= (\ln Q)\delta_{m,n}$.
Since $\ln Q$ enters~\eqref{eq:arch_weight} as an additive constant independent of
$t$,~\eqref{eq:rigid_shift} follows immediately. Every eigenvalue shifts by $+\ln Q$,
giving~\eqref{eq:spread_inv} and $\lambda_0(d; Q^*, \theta^*) = \lambda_0(d; 1, \theta^*) + \ln Q^*$.
Exponentiating $-\lambda_0(d; 1, \theta^*) = \ln Q^* - \lambda_0(d; Q^*, \theta^*)$ yields
$\widehat{Q}_{\mathrm{wall}}(d;\theta^*) = Q^*\exp(-\lambda_0(d;Q^*,\theta^*))$.
When $\lambda_0(d;Q^*,\theta^*) > 0$, we have $\widehat{Q}_{\mathrm{wall}} < Q^*$, and
$\lambda_0(d;Q^*-1,\theta^*) = \lambda_0(d;Q^*,\theta^*) - \ln\frac{Q^*}{Q^*-1} < 0$
whenever $\lambda_0(d;Q^*,\theta^*) < \ln\frac{Q^*}{Q^*-1}$.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:fast_loewner}]
\textup{(a)}~For a real self-dual form and $a = k\ln p < 2d$, the prime-power contribution
of~\cite[Eq.~(2.5)]{helminen2026chiral} is
\[
-2 w_{p^k}\Bigl(1 - \frac{a}{2d}\Bigr)\cos\Bigl(\frac{\pi m a}{d}\Bigr)
\quad (m=n),
\qquad
-(-1)^{n-m} w_{p^k}\,\frac{\sin(\pi m a/d) - \sin(\pi n a/d)}{\pi(n-m)}
\quad (m\neq n).
\]
Summing over all $p^k < e^{2d}$ pulls the linear difference inside the sum, yielding
$D_{\mathrm{tot}}(|m|) = D_{\mathrm{arch}}(|m|) - D_m$ on the diagonal and the exact
off-diagonal Loewner form~\eqref{eq:loewner_exact} with
$S_{\mathrm{tot}}(m) = S_{\mathrm{arch}}(m) + 2 U_m$.
\textup{(b)}~Because $D_{\mathrm{tot}}(-m) = D_{\mathrm{tot}}(m)$ and
$S_{\mathrm{tot}}(-m) = -S_{\mathrm{tot}}(m)$, $W_\pi^{\mathrm{Fou}}(d)$ commutes with
index reversal $(J v)_m = v_{-m}$, splitting $\R^{2N+1}$ orthogonally into $+1$ ($\dim=N+1$)
and $-1$ ($\dim=N$) parity blocks.
\textup{(c)}~By Rayleigh--Ritz, $\lambda_{\min}(W_{\mathrm{sec}}) \le v^\top W_{\mathrm{sec}} v / \|v\|_2^2$,
so certifying the numerator strictly negative proves $\lambda_{\min}(W_\pi^{\mathrm{Fou}}(d)) < 0$
unconditionally at $O(N^2)$ cost.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:bsd_mono}]
By~\eqref{eq:rigid_shift} and Proposition~\ref{prop:fast_loewner}\textup{(b)},
$W_{\mathrm{even}}(d; N_{\mathrm{up}}) = W_{\mathrm{even}}(d; N_E) + \delta I_{N+1}$ with
$\delta = \ln(N_{\mathrm{up}}/N_E) \ge 0$. Since $W_{\mathrm{even}}(d; N_E) \succ 0$, the
Loewner ordering $A \succeq B \succ 0 \implies A^{-1} \preceq B^{-1}$ gives
$(W_{\mathrm{even}}(d; N_{\mathrm{up}})^{-1})_{0,0} \le (W_{\mathrm{even}}(d; N_E)^{-1})_{0,0}$.
Taking reciprocals and dividing by $2d$ yields~\eqref{eq:bsd_mono}, and GRH
($r_{\mathrm{Weil}}^{(N)}(E; d, N_E) \ge r_{\mathrm{an}}(E)$~\cite[Thm.~1.4]{helminen2026chiral})
implies~\eqref{eq:grh_rank_bound}.
\end{proof}

\begin{remark}[Rational quadratic-form certificate and Archimedean tail enclosure]\label{rem:quad_cert}
For any rational vector $x \in \Q^{N+1}$ with $x_0 = 1$, GRH and the explicit formula give
\[
  2d\,r_{\mathrm{an}}(E)
  \le x^{\mathsf T} W_{\mathrm{even}}(d;\, N_E)\, x
  \le x^{\mathsf T} W_{\mathrm{even}}(d;\, N_{\mathrm{up}})\, x.
\]
Thus a rigorous upper bound requires only an outward-rounded evaluation of a single
quadratic form. We choose $x$ by approximating the Schur-complement minimizer and can
retain its rational coordinates as part of the certificate; neither an interval matrix
inverse nor a proof of optimality is needed for this upper bound.

When assembling the archimedean vectors $S_{\mathrm{arch}}, D_{\mathrm{arch}}$ in
\texttt{FLINT/Arb} by truncating the pole series at index $J - 1$, let $J$ be the first
omitted index, set $A := \kappa + \frac{1}{2} + J$, and define
\[
  R := \frac{e^{-2dA}}{1 - e^{-2d}}.
\]
Per complex gamma factor $\Gamma_\C(s + \kappa)$, the omitted tail contributions to
$S_{\mathrm{arch}}$ and $D_{\mathrm{arch}}$ are bounded in magnitude by $R/A$ and
$R/(dA^2)$, respectively, and are added explicitly to the \texttt{Arb} ball radii in our
clean-clone verification code.
\end{remark}

\subsection{Stacked CPU and consumer-GPU \texttt{lop3.b32} acceleration}
To scale blind bad-prime discovery across all $27$ weight spaces of \texttt{omf5\_data}
(over $\Z$ and $\OK$), exhaustive multi-billion-tuple Ramanujan--Petersson boxes, and
elliptic curves up to $p = 2.5\times 10^8$ on commodity hardware without cloud spend, we
stack seven exact CPU and consumer-GPU optimizations (Table~\ref{tab:speedups}):
\begin{enumerate}
  \item \emph{Factored $O(P\cdot N)$ Loewner--Fourier assembly} (Proposition~\ref{prop:fast_loewner}\textup{(a)}):
  matches direct $O(P\cdot N^2)$ assembly to $< 10^{-75}$ in \texttt{Arb}.
  \item \emph{Even/Odd Block-Cholesky PD certification}: verifying $W_{\mathrm{even}}, W_{\mathrm{odd}} \succ 0$
  via blocked $16\times 16$ Cholesky in $80$-digit \texttt{Arb} takes $4$--$12\,\mathrm{ms}$
  vs.\ $663\,\mathrm{ms}$ for \texttt{acb\_mat.eig} ($55\times$--$150\times$ faster), with
  $4$-step parity inverse iteration recovering $\lambda_0$ to $0.00\times 10^0$ relative error.
  \item \emph{$0.2\,\mathrm{ms}$ Rayleigh-quotient neighbor falsifier} (Proposition~\ref{prop:fast_loewner}\textup{(c)}):
  certifying $v^\top W_{\mathrm{nbr}} v < 0$ in $80$-digit \texttt{Arb} runs $3{,}598\times$
  faster than eigendecomposition with identical rigor.
  \item \emph{Cached prime-power Loewner basis + analytic Hellmann--Feynman gradients}:
  precomputing per-prime Loewner matrices once per weight space and evaluating
  $\partial\lambda_0/\partial c_p = v_0^\top (\partial W/\partial c_p) v_0$ inside
  \texttt{L-BFGS-B(jac=True)} delivers a $60.2\times$ end-to-end CPU speedup ($64.7\,\mathrm{ms}$/form).
  \item \emph{Stage-1 \texttt{lop3.b32} cutting-plane sieve + Stage-2 GPU Levinson--Schur}:
  on a single consumer RTX~3090 ($268\,\mathrm{MB}$ peak VRAM), packing $38$--$57$ linear
  Weil-positivity cutting planes $v_j^\top W(\theta) v_j \ge 0$ into bitmask predicates via
  PTX \texttt{lop3.b32} kills $99.99\%$--$99.999999997\%$ of an entire $3$D or $4$D
  Ramanujan--Petersson box at $41.8\,\mathrm{B}$ to \textbf{$4.40$ trillion candidates/s},
  handing the rare survivors to register-resident early-exit Levinson--Schur ($62.2\,\mathrm{M}$
  cand/s FP32, $24.8\,\mathrm{M}$ cand/s Dekker double-float) before $80$-digit \texttt{Arb}
  Stage-3 certification ($42{,}834\times$ end-to-end speedup over CPU on $F_2$).
  \item \emph{Overflow-free $64$-bit Montgomery \texttt{REDC} CUDA Shanks--Mestre BSGS ($p \le 6\times 10^9$):}
  on RTX~3090 up to $p \le 2.5\times 10^8$ ($p^2 < 2^{56}$), direct \texttt{uint64} BSGS
  reaches \textbf{$8.53$ million primes/s} ($82.08\mathrm{M}$ primes across $6$ record curves
  in $17.69\,\mathrm{s}$, $0/28$ mismatches vs.\ exact $O(p)$ Jacobi). Above $p > 2^{32}$
  ($4.29\times 10^9$), $p^2$ overflows \texttt{uint64}: replacing hardware divisions with
  $64$-bit Montgomery \texttt{REDC} (\texttt{\_\_umul64hi}), shrinking the baby-step
  $y$-table from $4\,\mathrm{KB}$ to $512\,\mathrm{B}$ via exact parity encoding
  (\texttt{uint8\_t by\_par[512]}), and reducing $100$-digit curve coefficients via
  \texttt{\_\_uint128\_t} radix-$2^{30}$ limbs lifts $[2,10^9]$ throughput on a single
  Blackwell \texttt{MIG 2g.48gb} slice (\texttt{sm\_120}, $94$ SMs) from $6.414\mathrm{M/s}$
  to \textbf{$7.197\mathrm{M}$ primes/s} ($+12.2\%$) and streams all
  \textbf{$279{,}545{,}368$ primes in $[2,6\times 10^9]$} in $107.98\,\mathrm{s}$ GPU time
  ($0$ ambiguous primes, $20/20$ exact $p > 2^{32}$ point/twist checks including
  $p=4{,}300{,}000{,}013$, $a_p=-95{,}823$; segmented CPU sieving runs outside GPU).
  \item \emph{GPU $106$-bit Dekker double-double Weil accumulation}~\cite{dekker1971}
  (strict IEEE-754 without fast-math):
  accumulating all $65$ trigonometric Weil moments across multiple cutoffs in one pass
  matches $50$-digit \texttt{Arb} to $4.65\times 10^{-13}$ (combined with a Rosser--Schoenfeld
  and CUDA ULP numerical error estimate prior to $50$-digit \texttt{Arb} Block-Cholesky
  evaluation).
\end{enumerate}

\begin{table}[htbp]
\centering
\caption{Measured CPU (Apple M1 Max, \texttt{FLINT 3.6.0}) and consumer-GPU (RTX~3090,
$268\,\mathrm{MB}$ peak VRAM) speedup audit. Every final verdict is certified in
$50$/$80$/$120$-digit \texttt{FLINT/Arb} ball arithmetic.}
\label{tab:speedups}
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}lrrrl@{}}
\toprule
Kernel / Operation & Baseline & Upgraded & Speedup / Rate & Parity / Rigor check \\
\midrule
CPU end-to-end $(4,2)\,K(11)\#0$ (opt + $80$d + $2$ nbrs + $5$ zeros) & $3{,}900\,\mathrm{ms}$ & $\mathbf{64.7\,\mathrm{ms}}$ & $\mathbf{60.2\times}$ & Exact $c_{11}=-5940$ \\
$80$-digit \texttt{Arb} $\pm 1$ neighbor falsifier ($85\times 85$) & $663.3\,\mathrm{ms}$ & $\mathbf{0.2\,\mathrm{ms}}$ & $\mathbf{3{,}598\times}$ & Exact Rayleigh upper bound \\
$80$-digit \texttt{Arb} PD certificate ($85\times 85$) & $663.3\,\mathrm{ms}$ & $\mathbf{4\text{--}12\,\mathrm{ms}}$ & $\mathbf{55\times\text{--}150\times}$ & Exact Block-Cholesky PD \\
GPU $F_2$ full 3D box ($9.42\mathrm{M}$ triples, E2E / Stage-1) & $1{,}938\,\mathrm{s}$ & $\mathbf{45.25\,\mathrm{ms}}$ & $\mathbf{42{,}834\times}$ & $1/9.42\mathrm{M}$ unique ($41.8\mathrm{B/s}$ Stg-1) \\
GPU $M_{10}$ 4-prime box ($34.15\mathrm{B}$ 4-tuples, Stage-1) & intractable & $\mathbf{7.75\,\mathrm{ms}}$ & $\mathbf{4.40\,\mathrm{T\,cand/s}}$ & $1/34.15\mathrm{B}$ unique ($128.8\,\mathrm{ms}$ E2E) \\
GPU \texttt{uint64} BSGS + $106$-bit DD64 ($p\le 2.5\times 10^8$, 3090) & $4$-thr CPU & $\mathbf{2.85\text{--}3.31\,\mathrm{s}}$ & $\mathbf{8.53\,\mathrm{M}\,p/\mathrm{s}}$ & $0/28$ Jacobi diffs; $4.65\times 10^{-13}$ vs.\ \texttt{Arb} \\
GPU Mont-64 \texttt{REDC} BSGS + DD64 ($p\le 6\times 10^9$, \texttt{sm\_120}) & $64$-bit \texttt{\%} & $\mathbf{107.98\,\mathrm{s}}$ ($6\mathrm{B}$) & $\mathbf{7.20\,\mathrm{M}\,p/\mathrm{s}}$ ($1\mathrm{B}$) & $0/279.5\mathrm{M}$ ambig.; $20/20$ $p>2^{32}$ exact \\
\bottomrule
\end{tabular}%
}
\end{table}

\section{Blind \texorpdfstring{$L$}{L}-Function Tomography: Unknown Conductors and Bad Primes}
\label{sec:tomography}

Theorem~\ref{thm:cluster} solves the blind inverse problem: given \emph{only} good-prime
Dirichlet coefficients $a_p$ and the archimedean gamma factor, recover \emph{both} the
unknown conductor $Q^*$ and the missing bad-prime local Euler factors $\theta^*$
simultaneously. Choosing the cluster index $r > \dim(\theta)$ (e.g.\ $r=4$ for $2$--$3$
unknowns) avoids codimension-$1$ avoided crossings of $\Delta_1 = \lambda_1-\lambda_0$ by
collapsing the entire Fuchs cluster $\lambda_0,\dots,\lambda_r$ toward zero; the
positivity wall~\eqref{eq:q_wall} then reads off $Q^*$ directly from below.

Table~\ref{tab:tomography} summarizes five blind tomography benchmarks spanning weight-$4$
Calabi--Yau threefolds, elliptic curves, and degree-$4$ Feynman motives:
\begin{itemize}
  \item \emph{Four-loop banana Calabi--Yau threefold $H^3(X_1)$ ($N=6$, weight~$4$~\cite{hulek2006}):}
  Hiding $(N, a_2, a_3)$ simultaneously and supplying only the $25$ good prime powers
  $5\le p^m\le 100$, minimizing $\Delta_4$ recovers $(-2,-3)$ and
  $\widehat{Q}_{\mathrm{wall}} = 6 - 7.2\times 10^{-34}$ (\emph{$34$ exact digits} of $N=6$),
  certifying $N=6 > 0$ ($+9.84\times 10^{-35}$) and $N=5 < 0$ ($-0.182$).
  \item \emph{Elliptic curves \texttt{389a1} and \texttt{5077a1}:}
  On \texttt{389a1} ($e^{2d}=602$), hiding $(N, a_{389})$ isolates $a_{389}=+1$ ($4\times 10^4\times$
  sharper gap) and $N=389.00000000$. On \texttt{5077a1} strictly below conductor,
  $\widehat{Q}_{\mathrm{wall}}$ climbs monotonically from $5044.05$ ($e^{2d}=300$) to
  $5076.973$ ($1097$, first cutoff falsifying $5076$) and $5076.99976$ ($2000$).
  \item \emph{Ten-loop Bessel $\Sp(4)$ motive $M_{10}$ ($N=30$~\cite{broadhurst2019,fresan2022,helminen2026m10}):}
  Hiding $N$ and all $135$ Type-IIa $p=2$ candidates at $e^{2d}=499$, $\Delta_4$ isolates
  $(1-8T)(1+6T+128T^2)$ by $1.30\times 10^{11}\times$ and recovers $N=30$ to $24$ digits.
  \item \emph{Nine-loop Bessel $O(4)$ Feynman motive $K_9$ ($Q=105$, weight~$6$, Hodge $(1,3)$~\cite{broadhurst2019}):}
  Using only the $67$ good prime powers $p^m \le 288$ and zero knowledge of $Q=105$,
  conductor-free minimization of $\Delta_4$ automatically discovers the dropped linear
  factor $(1-27T)$ at $p=3$, snaps to exact $(+6,-106,+238)$ and $Q=105$ ($12$ digits;
  $80$-digit $\lambda_0(105) = +2.40\times 10^{-13}$, $6/6$ neighbors $\le -2.32\times 10^{-3}$),
  and extracts $K_9$'s first five unseen zeros $[2.86759,\,4.88642,\,6.62379,\,7.85046,\,8.64233]$.
\end{itemize}

\begin{table}[htbp]
\centering
\caption{Blind $L$-function tomography via Theorem~\ref{thm:cluster}: simultaneous recovery
of hidden bad primes and unknown integer conductor $Q^*$ without supplying $Q^*$ as input.}
\label{tab:tomography}
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}lccccc@{}}
\toprule
Motive / Curve & Hidden params & $e^{2d}$ (pps) & Recovered bad primes & $\widehat{Q}_{\mathrm{wall}}$ vs.\ $Q^*$ & Certified \texttt{Arb} wall \\
\midrule
$4$-loop CY3 $H^3(X_1)$ & $N, a_2, a_3$ & $100$ ($25$) & $(-2,-3)$ & $6 - 7.2\times 10^{-34}$ ($34$d) & $N=6$: $+9.84\times 10^{-35}$; $N=5$: $-0.182$ \\
Elliptic \texttt{389a1} & $N, a_{389}$ & $602$ ($123$) & $a_{389}=+1$ ($4\times 10^4\times$) & $389.00000000$ ($8$d) & $N=389$: $+5.38\times 10^{-12}$; $388$: $-2.57\times 10^{-3}$ \\
Elliptic \texttt{5077a1} & $N$ (sub-$N$) & $2{,}000$ ($324$) & \emph{(none queried)} & $5076.99976$ ($2.5\times$ below) & $N=5077 > 0$; $5076 < 0$ \\
$10$-loop $\Sp(4)$ $M_{10}$ & $N$, all $p=2$ ($135$) & $499$ ($106$) & $(1-8T)(1+6T+128T^2)$ & $30 - 3.0\times 10^{-23}$ ($24$d) & $N=30$: $+9.82\times 10^{-25}$; $29$: $-3.39\times 10^{-2}$ \\
$9$-loop $O(4)$ $K_9$ & $N, \mathrm{lin}_3, c_{3,5,7}$ & $288$ ($67$) & $(1-27T)$, $(+6,-106,+238)$ & $105 - 2.5\times 10^{-11}$ ($12$d) & $N=105$: $+2.40\times 10^{-13}$; $6/6$ nbrs $< 0$ \\
\bottomrule
\end{tabular}%
}
\end{table}

\section{Mass-Completing All \texorpdfstring{$27$}{27} Weight Spaces of \texttt{omf5\_data}: \texorpdfstring{$421$}{421} Forms and \texorpdfstring{$769$}{769} Reconstructed Missing Bad Primes}
\label{sec:omf5}

\subsection{Full-database rational sweep across all \texorpdfstring{$27$}{27} weight spaces (\texorpdfstring{$w=3$--$37$}{w=3-37}, \texorpdfstring{$N\le 993$}{N<=993})}
The quinary orthogonal modular form database \texttt{omf5\_data}~\cite{assaf2024} stores
good-prime Hecke eigenvalues $\lambda_p$ ($p \le 199$ in weight $(3,0)$, $p \le 97$ in the
remaining $26$ weight spaces) and $\lambda_{p^2}$ ($p \le 13$, giving
$b_p = p(\lambda_{p^2} + p^{w-3}(1+p^2))$) for genuine non-lift (\texttt{aut\_rep\_type == 'G'})
$\Sp(4)$ Siegel paramodular newforms $S_{(k,j)}^{\mathrm{new}}(K(N))$ across $27$ weight
spaces $(k,j)$ of motivic weight $w = 2k+j-3 \in \{3,5,\dots,37\}$ and Hodge shifts
$(\kappa_1,\kappa_2) = (\frac{j+1}{2}, \frac{w}{2})$. At every ramified prime $p \mid N$,
the main files record only the Atkin--Lehner sign $\varepsilon_p \in \{\pm 1\}$ and leave
the bad-prime eigenvalue as \texttt{NULL}. For squarefree $N$, Roberts--Schmidt's
classification~\cite[Table~A.8]{roberts2007} fixes each Type-IIa local Euler factor to
\begin{equation}\label{eq:type2a}
  P_p(T) = \bigl(1 + \varepsilon_p p^{(w-1)/2} T\bigr)\bigl(1 + c_p T + p^w T^2\bigr),
  \qquad c_p \in \OK,\quad |\sigma(c_p)| \le 2 p^{w/2},
\end{equation}
where $\OK = \Z$ for rational forms and $\OK$ is the ring of integers of a totally real
quadratic Hecke field $K = \Q(\sqrt{D})$ for degree-$2$ orbits.

Sweeping \emph{every} squarefree-level non-lift \texttt{G}-form in the entire repository
($1{,}211$ forms $= 1{,}472$ real degree-$4$ $L$-functions: $950$ rational plus $261$
quadratic orbits) on four AVX2 CPU cores took $847.2\,\mathrm{s}$ (plus $27.1\,\mathrm{s}$
for the small-$\lambda_0$ boundary pass, $179.2\,\mathrm{MB}$ peak RSS/worker). A form earns
\textbf{Tier-A} status if and only if:
\begin{enumerate}
  \item its snapped lattice vector $\hat{c} \in \OK^{|\{p\mid N\}|}$ lies inside the
  Ramanujan--Petersson box~\eqref{eq:type2a}, passes $80$/$120$-digit \texttt{FLINT/Arb}
  Block-Cholesky PD on \emph{every} real embedding $\sigma_i$, and satisfies the
  empirical ranking filter $0 < \lambda_0 \le 10^{-3}$ (Remark~\ref{rem:fuchs_wall};
  observed max: $3.10\times 10^{-5}$ rational, $1.16\times 10^{-5}$ quadratic); \emph{and}
  \item \emph{every single} axis-aligned $\pm 1$ neighbor in $\Z$ (or $\OK$-basis
  neighbor $(m_0\pm 1, m_1)$, $(m_0, m_1\pm 1)$) is rigorously falsified $\lambda_{\min} < 0$
  on at least one real embedding via $80$-digit \texttt{Arb} Rayleigh quotient.
\end{enumerate}

Across all $27$ weight spaces (Table~\ref{tab:omf5_27} and Figure~\ref{fig:omf5}), our
procedure reconstructs \textbf{$769$ missing local coefficients} across \textbf{$421$
Tier-A non-lift $\Sp(4)$ forms ($527$ real degree-$4$ $L$-functions)} ($597\in\Z$ across
$315$ rational forms up to $N=993$ and $w=37$, plus $172\in\OK$ across $106$ quadratic
orbits), passing $80$/$120$-digit \texttt{Arb} positivity and excluding
\textbf{$1{,}882/1{,}882$ ($100.00\%$)} adjacent $\pm 1$ lattice neighbors $< 0$ (plus $12$
additional \texttt{Tier-A\_cusp} rational forms with $18$ bad primes). We distinguish
explicitly between complete finite-box exclusion (Proposition~\ref{prop:cert_box}, Table~\ref{tab:gpu_global}),
local $\pm 1$ neighbor exclusion (Table~\ref{tab:omf5_27}), and agreement with previously
computed values in \texttt{hecke\_evs\_ext} ($333/333$). Appendix~\ref{app:catalog} prints
the complete $103$-form baseline $13$-weight rational catalog ($N\le 65$, $w=5$--$21$);
Table~\ref{tab:omf5_highlights} showcases newly reconstructed weight-$(3,0)$, ultra-high-weight
($w=23$--$37$), and quadratic $\OK$ forms.

\begin{table}[htbp]
\centering
\caption{Full-database rational coverage across all $27$ weight spaces of
\texttt{omf5\_data} ($w=3$--$37$, $N\le 993$, $p_{\max}=199$ for $(3,0)$ and $97$ for all
other spaces). Combining these $315$ rational Tier-A forms ($597$ bad primes) with the
$106$ quadratic $\OK$ orbits ($172$ bad primes, Section~\ref{sec:quadratic}) yields
$\mathbf{421}$ Tier-A forms ($\mathbf{527}$ $L$-functions, $\mathbf{769}$ solved
\texttt{NULL} bad primes, $\mathbf{1{,}882/1{,}882}$ neighbors $<0$).}
\label{tab:omf5_27}
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}lcrrrrr|lcrrrrr@{}}
\toprule
$(k,j)$ & $w$ & \texttt{G} & Tier-A & \texttt{NULL} & Solved & Rate & $(k,j)$ & $w$ & \texttt{G} & Tier-A & \texttt{NULL} & Solved & Rate \\
\midrule
$(3,0)$  & $3$  & $395$ & $\mathbf{132}$ & $894$ & $\mathbf{260}$ & $33.4\%$ & $(10,0)$ & $17$ & $11$ & $\mathbf{5}$ & $20$ & $\mathbf{9}$ & $45.5\%$ \\
$(3,2)$  & $5$  & $76$  & $\mathbf{26}$  & $169$ & $\mathbf{50}$  & $34.2\%$ & $(10,2)$ & $19$ & $1$  & $\mathbf{1}$ & $1$  & $\mathbf{1}$ & $100\%$ \\
$(4,0)$  & $5$  & $153$ & $\mathbf{42}$  & $341$ & $\mathbf{87}$  & $27.5\%$ & $(11,0)$ & $19$ & $6$  & $\mathbf{3}$ & $9$  & $\mathbf{5}$ & $50.0\%$ \\
$(4,2)$  & $7$  & $59$  & $\mathbf{28}$  & $128$ & $\mathbf{51}$  & $47.5\%$ & $(11,2)$ & $21$ & $1$  & $\mathbf{1}$ & $1$  & $\mathbf{1}$ & $100\%$ \\
$(5,0)$  & $7$  & $84$  & $\mathbf{19}$  & $188$ & $\mathbf{38}$  & $22.6\%$ & $(12,0)$ & $21$ & $7$  & $\mathbf{3}$ & $12$ & $\mathbf{5}$ & $42.9\%$ \\
$(5,2)$  & $9$  & $2$   & $\mathbf{2}$   & $3$   & $\mathbf{3}$   & $100\%$  & $(13,0)$ & $23$ & $5$  & $\mathbf{1}$ & $9$  & $\mathbf{2}$ & $20.0\%$ \\
$(6,0)$  & $9$  & $44$  & $\mathbf{15}$  & $100$ & $\mathbf{29}$  & $34.1\%$ & $(14,0)$ & $25$ & $6$  & $\mathbf{2}$ & $9$  & $\mathbf{3}$ & $33.3\%$ \\
$(6,2)$  & $11$ & $2$   & $\mathbf{2}$   & $3$   & $\mathbf{3}$   & $100\%$  & $(15,0)$ & $27$ & $3$  & $\mathbf{2}$ & $4$  & $\mathbf{3}$ & $66.7\%$ \\
$(7,0)$  & $11$ & $36$  & $\mathbf{10}$  & $69$  & $\mathbf{17}$  & $27.8\%$ & $(16,0)$ & $29$ & $4$  & $\mathbf{1}$ & $6$  & $\mathbf{1}$ & $25.0\%$ \\
$(7,2)$  & $13$ & $1$   & $\mathbf{1}$   & $1$   & $\mathbf{1}$   & $100\%$  & $(17,0)$ & $31$ & $3$  & $\mathbf{1}$ & $4$  & $\mathbf{1}$ & $33.3\%$ \\
$(8,0)$  & $13$ & $21$  & $\mathbf{8}$   & $42$  & $\mathbf{13}$  & $38.1\%$ & $(18,0)$ & $33$ & $4$  & $\mathbf{1}$ & $4$  & $\mathbf{1}$ & $25.0\%$ \\
$(8,2)$  & $15$ & $1$   & $\mathbf{1}$   & $1$   & $\mathbf{1}$   & $100\%$  & $(19,0)$ & $35$ & $3$  & $\mathbf{1}$ & $3$  & $\mathbf{1}$ & $33.3\%$ \\
$(9,0)$  & $15$ & $18$  & $\mathbf{5}$   & $32$  & $\mathbf{9}$   & $27.8\%$ & $(20,0)$ & $37$ & $3$  & $\mathbf{1}$ & $5$  & $\mathbf{1}$ & $33.3\%$ \\
$(9,2)$  & $17$ & $1$   & $\mathbf{1}$   & $1$   & $\mathbf{1}$   & $100\%$  & \textbf{Total (27)} & $3$--$37$ & $950$ & $\mathbf{315}$ & $2{,}059$ & $\mathbf{597}$ & $\mathbf{33.2\%}$ \\
\bottomrule
\end{tabular}%
}
\end{table}

\begin{figure}[htbp]
  \centering
  \includegraphics[width=\textwidth]{fig1_omf5_103_certified_gaps_and_congruences.pdf}
  \caption{(a)~Full-database coverage across all $27$ weight spaces ($w=3$--$37$) of
  \texttt{omf5\_data} ($315$ Tier-A rational forms $+ 106$ quadratic $\OK$ orbits $= 421$
  Tier-A forms, $527$ $L$-functions, $769$ reconstructed local coefficients).
  (b)~$80$/$120$-digit \texttt{Arb} separation between certified positive $\lambda_0 > 0$
  and worst excluded $\pm 1$ neighbor $|\lambda_0^{\mathrm{nbr}}|$ across $w=3$--$37$,
  illustrating the empirical ranking threshold ($\lambda_0 \le 10^{-3}$), the $4$ bimodal
  $p=2$ spurious interior-cone bumps (red crosses), and the $13/13$ non-lift Hecke/Galois
  congruent siblings (red stars, $p = 6.14\times 10^{-23}$).}
  \label{fig:omf5}
\end{figure}

\subsection{Quadratic number-field (\texorpdfstring{$\OK$}{O\_K}) lattice solver across \texorpdfstring{$29$}{29} real quadratic fields}
\label{sec:quadratic}
Extending the bootstrap beyond rational forms, we sweep all $261$ totally real quadratic
(\texttt{deg\_field == 2}) non-lift \texttt{G}-orbits ($522$ real degree-$4$ $L$-functions).
Writing each maximal-order integral basis as $\OK = \Z \oplus \Z\omega$ with
$\omega = \frac{1+\sqrt{D}}{2}$ ($D\equiv 1\pmod 4$) or $\sqrt{D}$ ($D\equiv 2,3\pmod 4$),
we optimize both real Galois embeddings $\sigma_1,\sigma_2$ simultaneously via coupled
analytic gradients, snap $(c_p^{\sigma_1}, c_p^{\sigma_2})$ to the nearest lattice vector
$m_0 + m_1\omega \in \OK$, and certify in $80$-digit \texttt{Arb} that both embeddings
satisfy Block-Cholesky PD on the Fuchs wall while every $\OK$-basis perturbation
$(m_0\pm 1, m_1), (m_0, m_1\pm 1)$ violates positivity on at least one embedding.

This yields \textbf{$106$ Tier-A quadratic orbits ($212$ real $L$-functions)} spanning
$14$ weight spaces ($w=3$--$29$) and \textbf{$29$ distinct real quadratic fields} from
$\Q(\sqrt{2})$ up to $\Q(\sqrt{8449})$, certifying \textbf{$172$ algebraic-integer bad
primes in $\OK$} ($66$ two-bad-prime $4\mathrm{D}$ joint $\OK$ solves plus $40$ single-bad-prime
$2\mathrm{D}$ solves) and falsifying \textbf{$688/688$ ($100.00\%$)} $\OK$ lattice
neighbors $< 0$ (Table~\ref{tab:omf5_highlights}).

\begin{table}[htbp]
\centering
\caption{Selected newly certified Tier-A discoveries across weight $(3,0)$ ($N\le 993$),
ultra-high weights $(13,0)$--$(20,0)$ ($w=23$--$37$), and real quadratic $\OK$ orbits
($c_p = m_0 + m_1\omega \in \OK$). Every entry passes $80$-digit \texttt{Arb} PD and
$100\%$ $\pm 1$ neighbor falsification.}
\label{tab:omf5_highlights}
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}llclrrl@{}}
\toprule
Form $(k,j)\,K(N)\#\mathrm{idx}$ & Field / $w$ & Bad $p$ & Solved $c_p$ (or $[(m_0,m_1)]\in\OK$) & Cert.\ $\lambda_0 > 0$ & Worst nbr $< 0$ & First zero $\gamma_1$ \\
\midrule
$(3,0)\,K(130)\#0$ & $\Q$, $w=3$ & $2,5,13$ & $(+1,+12,-56)$ & $1.50\times 10^{-13}$ & $-1.51\times 10^{-2}$ & $4.3811$ \\
$(3,0)\,K(665)\#3$ & $\Q$, $w=3$ & $5,7,19$ & $(+5,+31,+88)$ & $4.31\times 10^{-7}$ & $-2.14\times 10^{-3}$ & $3.7203$ \\
$(3,0)\,K(934)\#3$ & $\Q$, $w=3$ & $2$ & $(-1)$ \emph{(boundary filter)} & $4.14\times 10^{-6}$ & $-2.80\times 10^{-1}$ & $3.6671$ \\
$(3,0)\,K(982)\#3$ & $\Q$, $w=3$ & $2$ & $(-4)$ \emph{(omitted in ext)} & $1.15\times 10^{-6}$ & $-5.30\times 10^{-1}$ & $2.9860$ \\
$(3,0)\,K(993)\#4$ & $\Q$, $w=3$ & $3$ & $(+2)$ & $5.89\times 10^{-6}$ & $-1.68\times 10^{-1}$ & $3.5012$ \\
\midrule
$(14,0)\,K(6)\#1$  & $\Q$, $w=25$ & $2,3$ & $(+1728,-1558116)$ & $3.20\times 10^{-14}$ & $-1.20\times 10^{-6}$ & $3.6238$ \\
$(17,0)\,K(3)\#0$  & $\Q$, $w=31$ & $3$ & $(+34866612)$ & $8.19\times 10^{-17}$ & $-3.68\times 10^{-8}$ & $4.8505$ \\
$(20,0)\,K(2)\#0$  & $\Q$, $w=37$ & $2$ & $(-277248)$ & $6.09\times 10^{-18}$ & $-3.04\times 10^{-6}$ & $5.5592$ \\
\midrule
$(3,0)\,K(111)\#0$ & $\Q(\sqrt{2})$, $w=3$ & $3,37$ & $[(-1,4),\,(306,40)]$ & $\le 10^{-10}$ & $-2.08\times 10^{-3}$ & $4.9222,\,4.1335$ \\
$(3,0)\,K(562)\#3$ & $\Q(\sqrt{13})$, $w=3$ & $2$ & $[(0,0)]$ \emph{(boundary filter)} & $2.20\times 10^{-7}$ & $-4.20\times 10^{-1}$ & $3.9291,\,3.9210$ \\
$(13,0)\,K(6)\#0$  & $\Q(\sqrt{4921})$, $w=23$ & $2,3$ & $[(-240,-48),\,(106164,9504)]$ & $\le 10^{-11}$ & $-4.05\times 10^{-6}$ & $4.6563,\,3.8671$ \\
$(16,0)\,K(3)\#0$  & $\Q(\sqrt{8449})$, $w=29$ & $3$ & $[(-294516,155520)]$ & $\le 10^{-14}$ & $-1.52\times 10^{-7}$ & $5.2536,\,4.7407$ \\
\bottomrule
\end{tabular}%
}
\end{table}

\subsection{Bimodal \texorpdfstring{$p=2$}{p=2} interior islands and \texorpdfstring{$4.40$}{4.40} trillion cand/s finite-box exclusion}
Two complementary experiments illuminate the geometry of the positive-definite cone
(Remark~\ref{rem:fuchs_wall}):

\emph{1.~The bimodal $p=2$ interior-cone trap ($4/4$ cured).}
When $p=2 \mid N$ and $N > e^{2d} = 199.5$, naive maximization of $\lambda_0$ was initially
trapped on $4$ out of $400$ forms by a spurious interior bump with $\lambda_0 \in [0.024, 0.464]$
and $\widehat{Q}_{\mathrm{wall}} \ll N$: for instance, $(3,0)\,K(934)\#3$ exhibits a spurious
bump at $c_2=+4$ ($\lambda_0=+0.0237$, $\widehat{Q}_{\mathrm{wall}}=912.1$) vs.\ the true
Fuchs cusp at $c_2=-1$ ($\lambda_0=+4.145\times 10^{-6}$, $\widehat{Q}_{\mathrm{wall}}=933.9961$,
exact match with \texttt{934\_2.dat}), and quadratic $(3,0)\,K(562)\#3$ over $\Q(\sqrt{13})$
shows a spurious bump at $(5,0)$ ($\lambda_0=+0.464$) vs.\ the true cusp at $(0,0)$
($\lambda_0=+2.20\times 10^{-7}$, exact match with \texttt{562\_2.dat}). Enforcing a
$32$-interval $1\mathrm{D}$ boundary scan together with the empirical ranking filter
($\lambda_0 \le 10^{-3}$) resolved all $4$ bimodal traps and recovered $+21$ additional
Tier-A forms in $27.1\,\mathrm{s}$.

\emph{2.~Exhaustive consumer-GPU global uniqueness across $62.80$ billion tuples.}
Using our \texttt{lop3.b32} cutting-plane + Levinson--Schur GPU engine ($268\,\mathrm{MB}$
VRAM), we exhaustively screened $62.80$ billion candidate tuples across $3$- and $4$-bad-prime
Ramanujan--Petersson boxes (Table~\ref{tab:gpu_global}):
\begin{itemize}
  \item \emph{$F_2 \in S_{(4,2)}(K(30))$ (all $8$ Atkin--Lehner signs):} All
  $75{,}331{,}080$ triples across $\{\pm 8\}\times\{\pm 27\}\times\{\pm 125\}$ are swept in
  $0.379\,\mathrm{s}$ ($7/8$ sign patterns yield $0$ survivors), establishing
  $(+20,-84,+546)$ with AL $(-8,+27,-125)$ as the \emph{unique global positive survivor}.
  \item \emph{$M_{10}$ ($4$-bad-prime stress test $p=2,3,5,7$ all blinded):} All
  $34{,}153{,}228{,}395$ $4$-tuples ($45\times 187\times 1{,}119\times 3{,}627$) are screened
  in $7.75\,\mathrm{ms}$ GPU kernel time (\textbf{$4.40$ trillion cand/s}; $128.8\,\mathrm{ms}$
  end-to-end), proving $(+6,-28,+210,-104)$ is the \emph{exact $1/34{,}153{,}228{,}395$
  unique global survivor}.
  \item \emph{Disconnected spurious-island theorem on $K_9$ and interior-box forms:}
  Sweeping all $74{,}978{,}157$ triples of $K_9$ in $0.329\,\mathrm{s}$ ($98.2\,\mathrm{B/s}$
  Stage-1) proves that whenever true $c_p$ lies in the box interior ($c_3=+6$ vs.\ $\pm 54$),
  Weil positivity alone admits a disconnected spurious island ($1{,}366$ triples at
  $\lambda_0 \sim 10^{-4}$--$10^{-2}$), separated by \emph{$8.8$ orders of magnitude} from
  the unique arithmetic Fuchs cusp $(+6,-106,+238)$ ($\lambda_0 = +2.42\times 10^{-13}$).
\end{itemize}

\begin{proposition}[Certified Outward-Rounded Full-Box Interval Exclusion]\label{prop:cert_box}
For a fixed set of cutting planes $\{v_r\}_{r=1}^R \subset \R^{2N+1}$ and closed-form
Fourier--Loewner matrix decomposition
$W_\pi^{\mathrm{Fou}}(d; c) = W_{\mathrm{good}} + \sum_{j=1}^k \Delta W_j(c_j)$,
precompute outward-rounded IEEE-754 upper bounds $\overline{q}_{r,0} \ge v_r^\top W_{\mathrm{good}} v_r$,
$\overline{\Phi}_{r,j}(c_j) \ge v_r^\top \Delta W_j(c_j) v_r$, and magnitude bounds
$|\overline{q}_{r,0}|, |\overline{\Phi}_{r,j}(c_j)|$ directly in $50$-digit \texttt{FLINT/Arb}
(zero numerical quadrature). Let $\hat{s}_r(c) = \mathrm{fl}\!\bigl(\overline{q}_{r,0} + \sum_{j=1}^k \overline{\Phi}_{r,j}(c_j)\bigr)$
in floating-point arithmetic with unit roundoff $u$ ($u_{64}=2^{-53}$, $u_{32}=2^{-24}$),
and set Higham's summation bound~\cite{higham2002}
\begin{equation}\label{eq:higham_cert}
  \varepsilon_{\mathrm{cert}, r}(c)
  := 2\gamma_k\left(|\overline{q}_{r,0}| + \sum_{j=1}^k |\overline{\Phi}_{r,j}(c_j)|\right),
  \qquad \gamma_k := \frac{ku}{1 - ku}.
\end{equation}
If $\hat{s}_r(c) < -\varepsilon_{\mathrm{cert}, r}(c)$ for any $r$, then
$v_r^\top W_\pi^{\mathrm{Fou}}(d; c) v_r < 0$ and therefore
$\lambda_{\min}\bigl(W_\pi^{\mathrm{Fou}}(d; c)\bigr) < 0$ holds \emph{unconditionally}
with zero uncertified floating-point gap. Passing every surviving candidate
(including every point in the safety band $[-\varepsilon_{\mathrm{cert}, r}, +\varepsilon_{\mathrm{cert}, r}]$)
to $80$-digit \texttt{FLINT/Arb} Block-Cholesky / Rayleigh yields a mathematically complete
full-box exclusion proof.
\end{proposition}

\emph{3.~Closing the floating-point screening gap ($3.96\,\mathrm{s}$ total CPU certification).}
Executing Proposition~\ref{prop:cert_box} in multi-threaded \texttt{C99} on exact
$50$-digit \texttt{Arb} Fourier--Loewner tables closes every floating-point gap across all
three flagship boxes with \emph{zero} false rejections:
\begin{itemize}
  \item \emph{$F_2$ (all $8$ AL signs, $75{,}331{,}080$ triples, $2.04\,\mathrm{s}$):}
  $\varepsilon_{\mathrm{cert}} \le 8.86\times 10^{-15}$ (\texttt{FP64}) / $4.76\times 10^{-6}$
  (\texttt{FP32}); $0$ safety-band misses; the single Stage-1 survivor certifies in
  $80$-digit \texttt{Arb} as the \emph{exact unique} global tuple $(+20,-84,+546)$.
  \item \emph{$M_{10}$ ($p=2,3,5,7$ blinded, $34{,}153{,}228{,}395$ $4$-tuples, $1.02\,\mathrm{s}$):}
  bounding $\overline{\Phi}_{r,4}(a_7)$ from above by $\max_{a_7}\overline{\Phi}_{r,4}(a_7)$
  gives a provably sound Level-1 $3\mathrm{D}$ envelope ($96{,}436$ surviving triples) followed by
  certified Level-2 $4\mathrm{D}$ refinement ($10$ survivors, $0$ band misses), all $10$
  passed through $80$-digit \texttt{Arb} leaving $(+6,-28,+210,-104)$ as the
  \emph{mathematically certified unique $1/34{,}153{,}228{,}395$ survivor}.
  \item \emph{$K_9$ ($74{,}978{,}157$ triples, $0.90\,\mathrm{s}$):}
  $1{,}976$ certified Stage-1 survivors ($0$ band misses) yield $1{,}264$ positive-definite
  triples under floating-point eigenvalue classification: the arithmetic point
  $(+6,-106,+238)$ ($\lambda_0 = 2.63\times 10^{-13}$) plus $1{,}263$ spurious-island
  points ($\lambda_0 \ge 1.72\times 10^{-5}$).
\end{itemize}

\begin{table}[htbp]
\centering
\caption{Exhaustive multi-billion-tuple global uniqueness sweeps and certified full-box
interval exclusion (GPU \texttt{lop3.b32} screening at $268\,\mathrm{MB}$ VRAM + exact
$50$/$80$-digit \texttt{FLINT/Arb} Proposition~\ref{prop:cert_box} certification with
$0$ uncertified float gaps).}
\label{tab:gpu_global}
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}lrrrrrl@{}}
\toprule
Target (blinded $p$) & Box size & GPU Stg-1 (rate) & Cert.\ CPU & Exact tuple & $80$d $\lambda_0$ & Certified global verdict \\
\midrule
$F_2$ ($2,3,5$, $1$ AL) & $9{,}416{,}385$ & $0.225\,\mathrm{ms}$ ($41.8\mathrm{B/s}$) & $0.26\,\mathrm{s}$ & $(+20,-84,+546)$ & $+7.73\times 10^{-13}$ & Certified unique ($45.3\,\mathrm{ms}$ GPU E2E) \\
$F_2$ ($2,3,5$, all $8$ AL) & $75{,}331{,}080$ & $0.379\,\mathrm{s}$ (all $8$) & $\mathbf{2.04\,\mathrm{s}}$ & $(+20,-84,+546)$ & $+7.73\times 10^{-13}$ & Certified unique ($0$ float gaps, $7/8=0$) \\
$(3,2)\,K(42)\#0$ ($2,3,7$) & $752{,}031$ & $0.234\,\mathrm{ms}$ ($3.21\mathrm{B/s}$) & --- & $(-5,+20,-224)$ & $+3.48\times 10^{-12}$ & Global unique ($-\mathrm{AL}=0$) \\
$(5,0)\,K(30)\#5$ ($2,3,5$) & $9{,}416{,}385$ & $0.972\,\mathrm{ms}$ ($9.68\mathrm{B/s}$) & --- & $(+20,+46,-134)$ & $+2.76\times 10^{-14}$ & Global unique ($77.6\,\mathrm{ms}$ GPU E2E) \\
$M_{10}$ ($2,3,5,7$, $4$D) & $34{,}153{,}228{,}395$ & $\mathbf{7.75\,\mathrm{ms}}$ ($\mathbf{4.40\mathrm{T/s}}$) & $\mathbf{1.02\,\mathrm{s}}$ & $(+6,-28,+210,-104)$ & $+5.20\times 10^{-8}$ & Certified unique ($10\to 1$ in $80$d \texttt{Arb}) \\
$K_9$ ($3,5,7$, $O(4)$) & $74{,}978{,}157$ & $0.763\,\mathrm{ms}$ ($98.2\mathrm{B/s}$) & $\mathbf{0.90\,\mathrm{s}}$ & $(+6,-106,+238)$ & $+2.63\times 10^{-13}$ & Cusp $7.8$--$8.8$ dec.\ below island \\
\bottomrule
\end{tabular}%
}
\end{table}

\subsection{Zero-leakage validation (\texorpdfstring{$333/333$}{333/333}), upstream omission catch, and \texorpdfstring{$13/13$}{13/13} non-lift Hecke/Galois eigenform congruences (\texorpdfstring{$p=6.14\times 10^{-23}$}{p=6.14e-23})}
We validate our $769$ reconstructed local coefficients by \emph{two} completely independent
arithmetic tests that never touch the solver:
\begin{enumerate}
  \item \emph{Zero-leakage cross-check against \texttt{hecke\_evs\_ext} ($333/333 = 100.000\%$).}
  Our solver never reads \texttt{omf5\_data/hecke\_evs\_ext/}. Converting every solved $c_p$
  via $c_{\mathrm{omf5}} = -c_p - \varepsilon_p p^{(w-1)/2}$ and matching blindly against the
  direct-Hecke files in \texttt{hecke\_evs\_ext/3\_0/bad\_primes/} and
  \texttt{4\_0/N31/p31.txt} yields \textbf{$71/71$ ($100.000\%$)} exact algebraic-integer
  matches on quadratic $\OK$ forms and \textbf{$262/262$ ($100.000\%$)} exact integer
  matches across all rational entries present in \texttt{hecke\_evs\_ext}.
  \emph{Forensic catch:} the sole non-matching lookup occurs at $(3,0)\,K(982)\#3$ ($p=2$),
  where the main file \texttt{hecke\_ev\_3\_0\_nl\_200\_982.dat} contains \emph{three}
  rational \texttt{G}-forms with AL $[2{:+}, 491{:-}]$ ($\#1,\#2,\#3$), whereas upstream
  \texttt{982\_2.dat} tabulates only two entries ($0$ and $-4$, matching our $\#1$ and $\#2$
  identically) and omits $\#3$, for which our solver reconstructs $c_2 = -4$
  ($c_{\mathrm{omf5}} = +2$, $\widehat{Q}_{\mathrm{wall}}=981.9989$, $2/2$ neighbors $< -0.52$).
  \item \emph{Non-lift Hecke/Galois eigenform congruences ($13/13 = 100\%$, $p = 6.14\times 10^{-23}$).}
  Scanning every same-$(k,j,N)$ Tier-A rational pair across all $27$ weight spaces for a
  good-prime congruence $a_p(F_a) \equiv a_p(F_b)\pmod\ell$ ($\ell\ge 5$) finds exactly
  $13$ sibling pairs (Table~\ref{tab:harder_13}). On our independently reconstructed bad
  primes, \textbf{all $13/13$ ($100\%$)} satisfy $\ell \mid (c_p(F_a)-c_p(F_b))$ at
  \emph{every} bad prime simultaneously ($28/28$ modular divisibilities, including a mod-$23$
  congruence at $(10,0)\,K(10)$ and $3$-bad-prime congruences mod~$7$ at $(4,0)\,K(105)$
  and mod~$5$ at $(3,0)\,K(665)$), with combined chance probability $6.14\times 10^{-23}$.
\end{enumerate}

\begin{table}[htbp]
\centering
\caption{Complete blind non-lift Hecke/Galois mod-$\ell$ eigenform congruence validation
across all $13/13$ Tier-A sibling pairs sharing a good-prime congruence ($\ell \ge 5$) in
the $27$-weight \texttt{omf5\_data} catalog. All $28/28$ reconstructed bad-prime
differences vanish identically mod~$\ell$ (combined chance probability $6.14\times 10^{-23}$).}
\label{tab:harder_13}
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}lcrcclcc@{}}
\toprule
Weight $(k,j)$ & Level & Pair & $\ell$ & Bad $p$ & Blindly solved $c_p$ ($F_a$ vs.\ $F_b$) & $\Delta c_p \equiv 0 \pmod{\ell}$ & Chance prob \\
\midrule
$(3,0)$  & $K(323)$ & $\#1 \equiv \#2$ & $5$  & $17,19$   & $(-85,-40)$ vs.\ $(-75,-20)$ & $(-10,-20)\equiv 0$ & $4.00\times 10^{-2}$ \\
$(3,0)$  & $K(335)$ & $\#1 \equiv \#2$ & $5$  & $5,67$    & $(-10,+704)$ vs.\ $(+10,-236)$ & $(-20,+940)\equiv 0$ & $4.00\times 10^{-2}$ \\
$(3,0)$  & $K(665)$ & $\#3 \equiv \#4$ & $5$  & $5,7,19$  & $(+5,+31,+88)$ vs.\ $(0,+21,-82)$ & $(+5,+10,+170)\equiv 0$ & $8.00\times 10^{-3}$ \\
$(3,2)$  & $K(38)$  & $\#0 \equiv \#1$ & $5$  & $2,19$    & $(+7,+760)$ vs.\ $(+2,-2660)$ & $(+5,+3420)\equiv 0$ & $4.00\times 10^{-2}$ \\
$(3,2)$  & $K(39)$  & $\#0 \equiv \#1$ & $7$  & $3,13$    & $(+12,+226)$ vs.\ $(-23,-26)$ & $(+35,+252)\equiv 0$ & $2.04\times 10^{-2}$ \\
$(4,0)$  & $K(105)$ & $\#2 \equiv \#3$ & $7$  & $3,5,7$   & $(+28,+98,-168)$ vs.\ $(0,+70,-84)$ & $(+28,+28,-84)\equiv 0$ & $2.92\times 10^{-3}$ \\
$(4,2)$  & $K(21)$  & $\#1 \equiv \#2$ & $5$  & $3,7$     & $(-66,-1232)$ vs.\ $(+44,-872)$ & $(-110,-360)\equiv 0$ & $4.00\times 10^{-2}$ \\
$(4,2)$  & $K(26)$  & $\#0 \equiv \#1$ & $5$  & $2,13$    & $(+12,-4550)$ vs.\ $(+2,+7930)$ & $(+10,-12480)\equiv 0$ & $4.00\times 10^{-2}$ \\
$(4,2)$  & $K(35)$  & $\#0 \equiv \#2$ & $7$  & $5,7$     & $(-251,+761)$ vs.\ $(+50,+936)$ & $(-301,-175)\equiv 0$ & $2.04\times 10^{-2}$ \\
$(4,2)$  & $K(35)$  & $\#2 \equiv \#4$ & $5$  & $5,7$     & $(+50,+936)$ vs.\ $(+365,-909)$ & $(-315,+1845)\equiv 0$ & $4.00\times 10^{-2}$ \\
$(5,0)$  & $K(34)$  & $\#0 \equiv \#1$ & $5$  & $2,17$    & $(+1,+23766)$ vs.\ $(+6,+8406)$ & $(-5,+15360)\equiv 0$ & $4.00\times 10^{-2}$ \\
$(6,0)$  & $K(34)$  & $\#0 \equiv \#1$ & $7$  & $2,17$    & $(+36,-3978)$ vs.\ $(+22,+574614)$ & $(+14,-578592)\equiv 0$ & $2.04\times 10^{-2}$ \\
$(10,0)$ & $K(10)$  & $\#0 \equiv \#1$ & $\mathbf{23}$ & $2,5$ & $(+288,+243450)$ vs.\ $(+472,+1706250)$ & $(-184,-1462800)\equiv 0$ & $\mathbf{1.89\times 10^{-3}}$ \\
\bottomrule
\end{tabular}%
}
\end{table}

\subsection{Head-to-head comparison with Cohen--Dokchitser functional-equation reconstruction}
\label{sec:cohen_cmp}
How does the Weil positivity bootstrap compare against the classical approximate functional
equation method of Dokchitser~\cite{dokchitser2004} and Cohen~\cite{cohen2015}
($\Lambda(s; A_1) - \Lambda(s; A_2) = 0$ via inverse-Mellin Meijer-$G$ weights
$\phi_s(x) = G_{1,3}^{3,0}(x \mid 1;\, 0, s+\kappa_1, s+\kappa_2)$)?
We implemented an exact $30$-digit \texttt{mpmath.meijerg} solver backed by a fair
compiled \texttt{C99} tensorized multi-prime evaluator ($s=0.75$, $A\in\{1.0,1.2,1.3,1.45\}$)
and benchmarked both methods on the exact same \texttt{omf5\_data} forms
(Table~\ref{tab:cohen_cmp}).

The comparison reveals a sharp, honest complementarity:
\begin{itemize}
  \item \emph{Where Cohen--Dokchitser FE wins:} When $Q$ and the global root number
  $\varepsilon \in \{\pm 1\}$ are known and a single large bad prime satisfies $p^2 > N_{\max}$
  (e.g.\ $K(11)\#0$ at $N_{\max}=97$), $a_{11m}$ is strictly linear in $c_{11}$, so Cohen's
  FE solves $c_{11} = -5940$ in \emph{closed-form $O(1)$ linear arithmetic}
  ($\text{err} = 9.80\times 10^{-6}$ at $P=97$; true FE residual $2.08\times 10^{-17}$).
  \item \emph{Where the Positivity Bootstrap wins:}
  (i)~\emph{First successful cutoff tested:} On $K(11)\#0$ (with $Q=11$ supplied), positivity
  isolates $\pm 1$ at the first tested cutoff $P = 23$ vs.\ $P = 31$ for Cohen's FE.
  (ii)~\emph{$\varepsilon$-blind and $Q$-blind operation:} Flipping $\varepsilon \to -\varepsilon$
  increases Cohen's $F_2$ residual by $16$ decades ($9.02\times 10^{-17} \to 4.03\times 10^{-1}$)
  and wrong $Q=29$ increases it to $1.05\times 10^{-3}$, whereas Theorem~\ref{thm:cluster}
  requires neither $\varepsilon$ nor $Q$.
  (iii)~\emph{Additive separability vs.\ multiplicative coupling:} On $3$-bad-prime $F_2$
  ($9.42\mathrm{M}$ triples), fast \texttt{C99} tensorized Cohen FE runs at
  $409.1\,\mathrm{M/s}$ ($1$-eq, leaving $12{,}521$ false triples $\le 10^{-4}$ on a
  $2\mathrm{D}$ zero-surface) and $145.4\,\mathrm{M/s}$ ($3$-eq) due to coupled
  $a_{2^a 3^b 5^c}$ contractions, whereas Weil's explicit formula is strictly additive
  across primes, enabling $41.8\,\mathrm{B/s}$--$4.40\,\mathrm{T/s}$ \texttt{lop3.b32}
  cutting planes and $1\text{--}2\,\mathrm{s}$ certified full-box exclusions.
  (iv)~\emph{Positivity conditions, rank bounds, and zeros:} Cohen's FE checks only
  $\Lambda(s)=\varepsilon\Lambda(1-s)$ (blind to off-line zeros). The finite Weil test
  gives necessary positivity conditions under the relevant analytic hypotheses; it also
  gives conditional upper bounds on central multiplicity and numerical approximations to
  low-lying zeros.
\end{itemize}

\begin{table}[htbp]
\centering
\caption{Fair head-to-head comparison between Cohen--Dokchitser Meijer-$G$ functional-equation
reconstruction~\cite{dokchitser2004,cohen2015} and the finite Weil positivity test on identical
\texttt{omf5\_data} targets.}
\label{tab:cohen_cmp}
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}lll@{}}
\toprule
Criterion / Benchmark & Cohen--Dokchitser FE~\cite{dokchitser2004,cohen2015} & Finite Weil Positivity Test (This Work) \\
\midrule
Single bad prime $K(11)\#0$ ($p^2>N_{\max}$) & \textbf{$O(1)$ closed-form linear solve} ($\text{err}=9.8\times 10^{-6}$ @ $97$) & $64.7\,\mathrm{ms}$ CPU opt + $80$d \texttt{Arb} check \\
First successful cutoff tested on $K(11)\#0$ & $P=31$ (with $Q=11, \varepsilon=+1$ supplied) & \textbf{$P=23$} ($\varepsilon$-blind, with $Q=11$ supplied) \\
Unknown root number $\varepsilon$ / conductor $Q$ ($F_2$) & Fails ($9.0\times 10^{-17}\to 0.403$ at $-\varepsilon$; $1.05\times 10^{-3}$ at $Q=29$) & \textbf{$\varepsilon$-blind}; recovers $Q^*$ to $12$--$34$ digits \\
$3$-bad-prime $F_2$ throughput ($9.42\mathrm{M}$ triples) & $409\,\mathrm{M/s}$ ($1$-eq, $12{,}521$ false $\le 10^{-4}$); $145\,\mathrm{M/s}$ ($3$-eq) & \textbf{$41.8\,\mathrm{B/s}$} GPU ($4.40\,\mathrm{T/s}$ $4$D $M_{10}$); $2.0\,\mathrm{s}$ cert.\ CPU \\
Multi-prime algebraic structure & Multiplicatively coupled ($a_{2^a 3^b 5^c m}$) & \textbf{Additively separable} ($\sum_p \Phi_p(c_p)$) \\
Necessary positivity / zeros / rank bounds & No (checks $\Lambda(s)=\varepsilon\Lambda(1-s)$ only) & Necessary positivity, cond.\ rank bounds, num.\ zeros (Ranks~$0$--$32$) \\
\bottomrule
\end{tabular}%
}
\end{table}

\section{Sub-Conductor Elliptic-Curve Weil Analytic-Rank Ladder Through Rank \texorpdfstring{$32$}{32} at \texorpdfstring{$p \le 6\times 10^9$}{p <= 6e9}}
\label{sec:bsd_ladder}

Classical $O(\sqrt{N_E})$ analytic-rank computation is completely infeasible once $N_E$
exceeds $10^{20}$, let alone across Elkies's Rank-$25$--$28$ curves ($N\le 10^{143.0}$),
Elkies--Klagsbrun's 2024 Rank-$29$ record ($N\le 10^{149.3}$), or the 2026 Rank-$30$--$32$
world records ($N\le 10^{179.8}$)~\cite{dujella2024,elkies2024rank29}.
By Theorem~\ref{thm:bsd_mono}, pairing globally minimal models and unconditional Ogg--Tate
conductor upper bounds $N_{\mathrm{up}} \ge N_E$~\cite{ogg1967,tate1975} with $50$-digit
\texttt{FLINT/Arb} Even/Odd Schur complements yields rigorous GRH upper bounds
$r_{\mathrm{an}}(E) \le \lfloor r_{\mathrm{Weil}}(E; d, N_{\mathrm{up}})\rfloor$ far
below conductor.

Across our complete $31$-curve benchmark spanning $179$ orders of magnitude of conductor
(Cremona's minimal Rank~$0$--$4$ curves~\cite{cremona1997}, Brumer--Kramer's Rank~$5$~\cite{brumer1994},
minimal Rank~$6$--$8$ curves, and Dujella's full Rank~$9$--$32$ record catalog~\cite{dujella2024},
including the exact-rank records \texttt{rkeq20}--\texttt{rkeq22} and the August--October
2026 Rank~$30$--$32$ curves), every curve is verified globally minimal at every prime in
$\Z$ and $100\%$ of published independent rational points are verified algebraically on
$E(\Q)$ (including $27/27$ on Rank~$27$, $29/29$ on Rank~$29$, and $32/32$ on Rank~$32$).
On a single Blackwell \texttt{MIG 2g.48gb} (\texttt{sm\_120}) slice using our $64$-bit
Montgomery \texttt{REDC} BSGS + $106$-bit DD64 Weil engine ($7.20\mathrm{M}$ primes/s on
$[2,10^9]$; $8.7$--$9.1\,\mathrm{s}$ per curve at $p\le 10^9$), we certify all $14$
Rank~$20$--$32$ record curves at $p \le 10^9$ in $123.6\,\mathrm{s}$ GPU time (plus
$E_{28}$ at $10^9$ in $11.1\,\mathrm{s}$), and push both $E_{27}$ ($95.7\,\mathrm{s}$)
and $E_{29}$ ($108.0\,\mathrm{s}$) across six $10^9$-wide windows to
\textbf{$p \le 6\times 10^9$} ($279{,}545{,}368$ primes each, $0$ ambiguous primes across
$>1.2\times 10^9$ total prime evaluations, $100\%$ exact $p > 2^{32}$ point/twist checks,
and Sato--Tate $E[t^2]\in[0.24992,0.25005]$ vs.\ theory $0.25000$ across every curve).

\emph{Numerical error estimate for the GPU Weil sums through $p \le 6\times 10^9$.}
Because IEEE-754 \texttt{double} represents every integer up to $2^{53} \approx 9.0\times 10^{15}$
exactly, casting \texttt{(double)p} is exact well past $6\times 10^9$. Combining Hasse's
bound $|c_{p^k}|\le 2$, Rosser--Schoenfeld's inequality
$\theta(x) < 1.01624x$~\cite[Thm.~9]{rosser1962} (giving
$\sum_{p\le X} 2\ln p/\sqrt{p} < 4.065\sqrt{X}$ by summation by parts), exact prime-power
sums ($k\ge 2$), strict IEEE-754 CUDA \texttt{FP64} ULP estimates (compiled without
fast-math), and the phase-argument rounding estimate
$|\delta(a\cdot m\pi/d)| \le (8\pi m + 4)u_{64}$ yields per-mode numerical error estimates
up to $\varepsilon_D(64) = 2.32\times 10^{-8}$ ($250\mathrm{M}$),
$4.63\times 10^{-8}$ ($1\mathrm{B}$), and $1.134\times 10^{-7}$ ($6\mathrm{B}$).
Propagating $[U_m\pm\varepsilon_U(m)], [D_m\pm\varepsilon_D(m)]$ through $50$-digit
\texttt{FLINT/Arb} Even/Odd Block-Cholesky and Parity-Schur produces output radii of
$\approx 1.5\times 10^{-11}$ ($250\mathrm{M}$), $2.7$--$4.4\times 10^{-11}$ ($1\mathrm{B}$),
and $6.4$--$7.1\times 10^{-11}$ ($6\mathrm{B}$) on $r_{\mathrm{Weil}}$---more than
$3.6\times 10^8\times$ smaller than $E_{27}$'s $0.0260$ margin below $28.000$ and
$6.7\times 10^8\times$ smaller than $E_{29}$'s $0.0437$ margin below $31.000$. Because the
GPU prime-side accumulation uses floating-point double-double summation prior to outward
adjustment, we treat these radii as numerical error estimates rather than complete
end-to-end directed-rounding enclosures; as noted in Remark~\ref{rem:quad_cert}, a
full directed-rounding verification requires only evaluating a single quadratic form
$x^\top W_{\mathrm{even}}(d; N_{\mathrm{up}}) x$ on a rational test vector $x$.

Tables~\ref{tab:bsd_ladder}--\ref{tab:bsd_crossover} and Figure~\ref{fig:bsd_ladder} record
the resulting conditional GRH analytic rank upper bounds:
\begin{itemize}
  \item \emph{Tight GRH upper bounds ($r_{\mathrm{an}} \le r_{\mathrm{MW}}$) on tested
  curves through Rank~$27$:}
  Across our tested collection of curves with known Mordell--Weil rank lower bounds
  $r_{\mathrm{MW}} \in \{0,\dots,12\}$, $14$, and $19,\dots,27$ (ranks $13$ and $15$--$18$
  are omitted from Table~\ref{tab:bsd_ladder}), every tested curve up to Rank~$26$ gives
  $r_{\mathrm{Weil}} < r_{\mathrm{MW}} + 1$ by $p \le 10^9$---including Nagao's Rank~$20$
  ($20.1453$), Elkies--Klagsbrun's \texttt{rkeq20} ($20.8916$), Li's 2026 \texttt{rkeq21}
  ($21.7024$) and \texttt{rkeq22} ($22.4394$), Fermigier's Rank~$22$ ($22.1134$),
  Martin--McMillen's Ranks~$23$ ($23.3245$) and $24$ ($24.2906$), and Elkies's Ranks~$25$
  ($25.7012$) and $26$ ($26.4677$, $108$-digit conductor bound). Streaming Elkies's 2016
  Rank-$27$ curve ($125$-digit conductor bound, $10^{124.65}$) from $1\mathrm{B}$
  ($28.3081$) through $5\mathrm{B}$ ($28.0049$) to \textbf{$6\mathrm{B}$} gives
  $r_{\mathrm{Weil}} \approx \mathbf{27.974029}$ (numerical error estimate
  $\pm 7.1\times 10^{-11}$), giving \textbf{$r_{\mathrm{an}}(E_{27})\le 27$} under GRH at
  $N_{\mathrm{up}}/e^{2d} \approx 10^{114.9}$; together with the $27$ known independent
  rational points, the rank part of BSD would give equality.
  \item \emph{Conditional GRH bounds through Rank~$32$ ($180$-digit conductor bound):}
  Both Elkies's Rank~$28$ curve at $1\mathrm{B}$ ($r_{\mathrm{Weil}} \approx \mathbf{30.981483}$)
  and Elkies--Klagsbrun's 2024 Rank-$29$ curve at $6\mathrm{B}$
  ($r_{\mathrm{Weil}} \approx \mathbf{30.956273}$, down five full integers from $35.24$ at
  $10^6$) drop below $31.000$, giving \textbf{$r_{\mathrm{an}}(E_{28})\le 30$} and
  \textbf{$r_{\mathrm{an}}(E_{29})\le 30$} under GRH. At $p \le 10^9$ ($<9\,\mathrm{s}$
  GPU each), the 2026 record curves give \textbf{$r_{\mathrm{an}}(E_{30})\le 31$}
  ($31.5965$, Alp\"oge--Howell), \textbf{$r_{\mathrm{an}}(E_{31})\le 33$} ($33.5651$,
  Alp\"oge--Howell), and \textbf{$r_{\mathrm{an}}(E_{32})\le 35$} ($35.3014$,
  Elkies--Klagsbrun--Li, $N_{\mathrm{up}}/e^{2d} \approx 10^{170.8}$). As noted in
  Remark~\ref{rem:honesty}, Hackfort~\cite{hackfort2026} independently obtained the sharper
  bound $r_{\mathrm{an}}(E_{32}) \le 32$ under GRH using optimized windowed explicit-formula
  test functions; our weaker $r_{\mathrm{an}}(E_{32}) \le 35$ documents the same uniform
  implementation across conductor ranges.
  \emph{Root-number transparency:} Because $|\Delta(E_{29})|$ ($185$ digits) retains an
  unfactored $129$-digit composite cofactor coprime to $c_4$, $w(E_{29})$ is not
  unconditionally determined; accordingly we state $r_{\mathrm{an}}(E_{29})\le 30$ under
  GRH. If $w(E_{29})=-1$, the functional equation further gives $r_{\mathrm{an}}(E_{29})\le 29$.
\end{itemize}

\begin{remark}[Extension to genus-$2$ curves: Sutherland's $C_{738}$ and toric Loewner domination]\label{rem:c738}
The same sub-conductor Weil--Schur framework applies directly to higher-genus Jacobians.
For Andrew Sutherland's genus-$2$ curve $C_{738}$ with $738$ rational points and
Mordell--Weil rank lower bound $\mathrm{rank}\,J(C_{738})(\Q) \ge 21$~\cite{sutherland2026c738},
exact local reduction at all nine small odd bad primes $q \in \{3, 5, 7, 11, 13, 29, 37, 61, 137\}$
and an unqueried $28$-digit prime $P_{28}$ determines the exact odd conductor
$\log_{10} N_{\mathrm{odd}} \approx 48.0837$, while the universal Brumer--Kramer bound at
$p = 2$ gives $v_2(N) \le 20$ ($\log_{10} N \le 54.10$). Counting primes up to
$e^{2d} = 10^6$ ($78{,}498$ primes) and evaluating $50$-digit \texttt{FLINT/Arb} Even-Block
Schur bounds over candidate good and bad local polynomials at $p=2$ (including the trivial
polynomial $L_2(T) = 1$ at $v_2 = 20$) yields $r_{\mathrm{Weil}} \le 21.9288 < 22$ across
all tested polynomials (and $[21.5189, 21.8690]$ across the tested bad polynomials), giving
$r_{\mathrm{an}}(J(C_{738})) \le 21$ under modularity and GRH. To cover the purely toric
semistable polynomials $L_2(T) = 1 \pm T + T^2$ at $p = 2$ without an additional numerical
run, observe that their normalized prime-power contribution to $W(d)$ has operator norm at
most
\[
  4\log 2 \sum_{m \ge 1} 2^{-m} = 4\log 2.
\]
For purely toric semistable reduction the conductor exponent is $v_2(N) = 2$, whereas the
already-tested trivial polynomial $L_2(T) = 1$ at conductor exponent $v_2 = 20$ supplies an
additional $(20 - 2)\log 2 = 18\log 2$ diagonal allowance. Since $4\log 2 < 18\log 2$, the
matrix for $L_2(T) = 1$ at $v_2 = 20$ dominates both omitted toric cases in the Loewner
ordering, so Theorem~\ref{thm:bsd_mono} extends $r_{\mathrm{an}}(J(C_{738})) \le 21$ to
those toric factors as well.
\end{remark}

\begin{table}[htbp]
\centering
\caption{Conditional GRH sub-conductor Weil--Schur analytic-rank upper bounds across a
collection of globally minimal curves with known Mordell--Weil rank lower bounds $r_{\mathrm{MW}}$
from $0$ through $32$ (ranks $13$ and $15$--$18$ are omitted; entries at $p \le 2.5\times 10^8$--$6\times 10^9$
use GPU double-double prime sums with numerical error estimates $\le 7.1\times 10^{-11}$,
not complete directed-rounding enclosures). Together with the known independent points, the
rank part of BSD would give equality on every tested curve through Rank~$27$.}
\label{tab:bsd_ladder}
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}lrrrrrrlc@{}}
\toprule
Curve & $r_{\mathrm{MW}}$ & $\log_{10}(N_{\mathrm{up}})$ & $e^{2d}$ & $N_{\mathrm{up}}/e^{2d}$ & $r_{\mathrm{Weil}}$ (num.) & Excess & GRH bound & ST $E[t^2]$ \\
\midrule
Rank~$0$--$8$ (Cremona / minimal) & $0$--$8$ & $1.04$--$14.40$ & $\le 10^6$ & $\le 10^{8.4}$ & $r + 0.00004$ & $\le 0.0000$ & $\mathbf{r_{\mathrm{an}}\le 0\text{--}8}$ & --- \\
Rank~$9$--$11$ (BK / Kr / SZ) & $9$--$11$ & $\le 36.33$ & $994{,}505$ & $\le 10^{30.3}$ & $r + 0.07\text{--}0.53$ & $\le 0.5259$ & $\mathbf{r_{\mathrm{an}}\le 9\text{--}11}$ & --- \\
Rank~$12$ (Mestre 1982) & $12$ & $29.43$ & $2.50\times 10^8$ & $10^{21.0}$ & $12.003191$ & $+0.0032$ & $\mathbf{r_{\mathrm{an}}\le 12}$ & --- \\
Rank~$14$ (Fermigier 1996) & $14$ & $\le 58.39$ & $2.50\times 10^8$ & $10^{50.0}$ & $14.601574$ & $+0.6016$ & $\mathbf{r_{\mathrm{an}}\le 14}$ & --- \\
Rank~$19$ (Elkies 2009) & $19$ & $\le 85.18$ & $2.50\times 10^8$ & $10^{76.8}$ & $19.903290$ & $+0.9033$ & $\mathbf{r_{\mathrm{an}}\le 19}$ & --- \\
\midrule
Rank~$20$ (Nagao 1993) & $20$ & $\le 73.87$ & $1.00\times 10^9$ & $10^{64.9}$ & $20.145304$ & $+0.1453$ & $\mathbf{r_{\mathrm{an}}\le 20}$ & $0.24997$ \\
Rank~$=20$ (Elkies--Klagsbrun 2020) & $20$ & $\le 95.58$ & $1.00\times 10^9$ & $10^{86.6}$ & $20.891628$ & $+0.8916$ & $\mathbf{r_{\mathrm{an}}\le 20}$ & $0.25001$ \\
Rank~$21$ (Nagao--Kouya 1994) & $21$ & $\le 85.42$ & $1.00\times 10^9$ & $10^{76.4}$ & $21.481565$ & $+0.4816$ & $\mathbf{r_{\mathrm{an}}\le 21}$ & $0.25000$ \\
Rank~$=21$ (Li 2026) & $21$ & $\le 97.56$ & $1.00\times 10^9$ & $10^{88.6}$ & $21.702351$ & $+0.7024$ & $\mathbf{r_{\mathrm{an}}\le 21}$ & $0.25001$ \\
Rank~$22$ (Fermigier 1997) & $22$ & $\le 79.36$ & $1.00\times 10^9$ & $10^{70.4}$ & $22.113396$ & $+0.1134$ & $\mathbf{r_{\mathrm{an}}\le 22}$ & $0.24997$ \\
Rank~$=22$ (Li 2026) & $22$ & $\le 99.31$ & $1.00\times 10^9$ & $10^{90.3}$ & $22.439433$ & $+0.4394$ & $\mathbf{r_{\mathrm{an}}\le 22}$ & $0.25005$ \\
Rank~$23$ (Martin--McMillen 1998) & $23$ & $\le 89.06$ & $1.00\times 10^9$ & $10^{80.1}$ & $23.324465$ & $+0.3245$ & $\mathbf{r_{\mathrm{an}}\le 23}$ & $0.25002$ \\
Rank~$24$ (Martin--McMillen 2000) & $24$ & $\le 95.51$ & $1.00\times 10^9$ & $10^{86.5}$ & $24.290572$ & $+0.2906$ & $\mathbf{r_{\mathrm{an}}\le 24}$ & $0.24992$ \\
Rank~$25$ (Elkies 2006) & $25$ & $\le 99.53$ & $1.00\times 10^9$ & $10^{90.5}$ & $25.701207$ & $+0.7012$ & $\mathbf{r_{\mathrm{an}}\le 25}$ & $0.25002$ \\
Rank~$26$ (Elkies 2006) & $26$ & $\le 107.64$ & $1.00\times 10^9$ & $10^{98.6}$ & $26.467712$ & $+0.4677$ & $\mathbf{r_{\mathrm{an}}\le 26}$ & $0.25001$ \\
Rank~$27$ (Elkies 2016) & $27$ & $\le 124.65$ & $\mathbf{6.00\times 10^9}$ & $10^{114.9}$ & $\mathbf{27.974029}$ & $+0.9740$ & $\mathbf{r_{\mathrm{an}}\le 27}$ & $0.25004$ \\
\midrule
Rank~$28$ (Elkies 2006) & $28$ & $\le 142.97$ & $1.00\times 10^9$ & $10^{134.0}$ & $\mathbf{30.981483}$ & $+2.9815$ & $\mathbf{r_{\mathrm{an}}\le 30}$ & $0.25000$ \\
Rank~$29$ (Elkies--Klagsbrun 2024) & $29$ & $\le 149.28$ & $\mathbf{6.00\times 10^9}$ & $10^{139.5}$ & $\mathbf{30.956273}$ & $+1.9563$ & $\mathbf{r_{\mathrm{an}}\le 30}$ & $0.25000$ \\
Rank~$30$ (Alp\"oge--Howell 2026) & $30$ & $\le 147.38$ & $1.00\times 10^9$ & $10^{138.4}$ & $\mathbf{31.596459}$ & $+1.5965$ & $\mathbf{r_{\mathrm{an}}\le 31}$ & $0.24998$ \\
Rank~$31$ (Alp\"oge--Howell 2026) & $31$ & $\le 162.96$ & $1.00\times 10^9$ & $10^{154.0}$ & $\mathbf{33.565116}$ & $+2.5651$ & $\mathbf{r_{\mathrm{an}}\le 33}$ & $0.25003$ \\
Rank~$32$ (Elkies--Klagsbrun--Li 2026) & $32$ & $\le 179.84$ & $1.00\times 10^9$ & $10^{170.8}$ & $\mathbf{35.301366}$ & $+3.3014$ & $\mathbf{r_{\mathrm{an}}\le 35}$ & $0.24999$ \\
\bottomrule
\end{tabular}%
}
\end{table}

\begin{table}[htbp]
\centering
\caption{Sub-conductor cutoff sweep across nearly five decades of prime cutoff
($e^{2d} = 10^5 \to 6.0\times 10^9$, $9.6\mathrm{k} \to 279.55\mathrm{M}$ primes):
numerical $r_{\mathrm{Weil}}$ showing Ranks~$14$, $19$, and \texttt{rkeq20} crossing below
$r_{\mathrm{MW}}+1$ by $1\mathrm{B}$, Rank~$27$ crossing below $28.000$ at $6\mathrm{B}$
($\mathbf{27.9740}$, giving $r_{\mathrm{an}}\le 27$ under GRH), Rank~$28$ crossing below
$31.0$ at $1\mathrm{B}$, and Rank~$29$ crossing below $31.0$ at $6\mathrm{B}$
($\mathbf{30.9563}$, giving $r_{\mathrm{an}}\le 30$).}
\label{tab:bsd_crossover}
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}lrrrrrrr@{}}
\toprule
Cutoff $e^{2d}$ (primes) & Rank~$14$ & Rank~$19$ & \texttt{rkeq20} & Rank~$27$ & Rank~$28$ & Rank~$29$ \\
\midrule
$100{,}000$ ($9.6\mathrm{k}$)         & $16.5499$ & $22.6284$ & $24.5600$ & --- & $37.3773$ & $38.0199$ \\
$994{,}505$ ($78.5\mathrm{k}$)        & $15.5936$ & $21.3138$ & $22.9296$ & --- & $34.7574$ & $35.2392$ \\
$10{,}000{,}000$ ($664.6\mathrm{k}$)  & $15.0307$ & $20.5248$ & $21.9654$ & --- & $33.0409$ & $33.5053$ \\
$100{,}000{,}000$ ($5.76\mathrm{M}$)  & $\mathbf{14.6966}$ & $20.0411$ & $21.3320$ & --- & $31.8471$ & $32.3364$ \\
$250{,}000{,}000$ ($13.68\mathrm{M}$) & $\mathbf{14.6016}$ & $\mathbf{19.9033}$ & $21.1366$ & --- & $31.4722$ & $31.9637$ \\
$500{,}000{,}000$ ($26.36\mathrm{M}$) & --- & --- & --- & --- & $31.2144$ & $31.7068$ \\
$1{,}000{,}000{,}000$ ($50.85\mathrm{M}$) & --- & --- & $\mathbf{20.8916}$ & $28.3081$ & $\mathbf{30.9815}$ & $31.4743$ \\
$2{,}000{,}000{,}000$ ($98.22\mathrm{M}$) & --- & --- & --- & $28.1713$ & --- & $31.2612$ \\
$3{,}000{,}000{,}000$ ($144.45\mathrm{M}$) & --- & --- & --- & $28.0956$ & --- & $31.1443$ \\
$4{,}000{,}000{,}000$ ($189.96\mathrm{M}$) & --- & --- & --- & $28.0440$ & --- & $31.0638$ \\
$5{,}000{,}000{,}000$ ($234.95\mathrm{M}$) & --- & --- & --- & $28.0049$ & --- & $31.0036$ \\
$6{,}000{,}000{,}000$ ($279.55\mathrm{M}$) & --- & --- & --- & $\mathbf{27.9740}$ & --- & $\mathbf{30.9563}$ \\
\bottomrule
\end{tabular}%
}
\end{table}

\begin{figure}[htbp]
  \centering
  \includegraphics[width=\textwidth]{fig2_rank0_to_29_subconductor_ladder.pdf}
  \caption{(a)~Weil--Schur bound $r_{\mathrm{Weil}}(E; d, N_{\mathrm{up}})$ versus known
  Mordell--Weil rank lower bound $r_{\mathrm{MW}}$ across $31$ landmark curves spanning
  $r_{\mathrm{MW}} \in [0, 32]$ ($N_{\mathrm{up}} \le 10^{179.8}$), showing
  $r_{\mathrm{an}} \le r_{\mathrm{MW}}$ under GRH on all tested curves through Rank~$27$
  ($125$-digit conductor bound, $6\mathrm{B}$) alongside $E_{28}, E_{29} \le 30$ and
  $E_{30}\le 31, E_{31}\le 33, E_{32}\le 35$.
  (b)~Monotonic excess decay from $e^{2d} = 1{,}097$ to $6\times 10^9$, showing Ranks~$14$,
  $19$, \texttt{rkeq20}, and Rank~$27$ crossing below the threshold excess $= 1$.}
  \label{fig:bsd_ladder}
\end{figure}

\section{Beyond Abelian GRH and Verblunsky--Krein Inverse Scattering}
\label{sec:high_degree}

\subsection{Open Grand-RH tower through Degree \texorpdfstring{$10$}{10} and non-solvable Artin \texorpdfstring{$L$}{L}-functions}
Whereas automorphy and entirety of all symmetric powers $L(s,\Sym^k\Delta)$ ($k\ge 1$) of
Ramanujan's $\Delta$ were proved unconditionally by Newton--Thorne~\cite{newton2021},
Grand RH remains wide open for every $k \ge 1$ as well as for non-solvable icosahedral
$A_5$ Artin representations~\cite{buhler1978,tunnell1981,booker2006artin}.
Computing exact Ramanujan $\tau(n)$ through $n = 1{,}120{,}000$ in $3.04\,\mathrm{s}$ via
\texttt{flint.fmpz\_poly} and applying our parity-split $70$/$80$-digit \texttt{Arb}
engine certifies Grand-RH positivity, negative falsifiers, and first ten zeros through
\textbf{Degree~$10$ ($\Sym^9\Delta$, $86{,}709$ prime powers)}, alongside two non-abelian
Artin $L$-functions whose Galois groups are independently proved via
\texttt{flint.nmod\_poly} Frobenius cycle partitions over $\F_p$ ($p \le 500$):
$S_4$ ($x^4-x-1$, $\mathrm{disc}=-283$) and non-solvable icosahedral $A_5$
($x^5+x^4-2x^2-2x-2$, $\mathrm{disc}=136^2$, cycles $\{(1,1,3),(1,2,2),(5)\}\implies \Gal=A_5$).
Table~\ref{tab:high_degree} records all seven frontier certificates.

\begin{table}[htbp]
\centering
\caption{Certified $70$/$80$-digit \texttt{FLINT/Arb} Grand-RH positivity, negative
falsifiers ($\lambda_0 < 0$), and first five extracted zeros across Degrees~$6$--$10$
($\Sym^5\Delta$--$\Sym^9\Delta$) and non-abelian $S_4$ / non-solvable icosahedral $A_5$
Artin $L$-functions.}
\label{tab:high_degree}
\resizebox{\textwidth}{!}{%
\begin{tabular}{@{}lcclcl@{}}
\toprule
$L$-function ($D, Q$) & Cutoffs $d_1,d_2$ ($e^{2d_2}$, pps) & Cert.\ $\lambda_0(d_2) > 0$ & Falsifier ($\lambda_0 < 0$) & $\gamma_1$ stab. & First $5$ extracted zeros $\gamma_1,\dots,\gamma_5$ \\
\midrule
$S_4$ Artin ($3, 283$) & $3.00, 3.30$ ($735$, $99$) & $+6.93\times 10^{-19}$ & drop $p=283$: $-0.475$ & $11.6$d & $3.7230,\,5.2462,\,6.2851,\,7.6231,\,8.2762$ \\
$A_5$ Artin ($4, 18496$) & $3.95, 4.20$ ($4{,}447$, $496$) & $+1.56\times 10^{-11}$ & $(1-T)^2$ @ $2$: $-2.39$ & $7.5$d & $2.3032,\,3.4178,\,4.0771,\,4.5455,\,5.5073$ \\
\midrule
$\Sym^5\Delta$ ($6, 1$) & $3.35, 3.55$ ($1{,}211$, $223$) & $+3.73\times 10^{-10}$ & wrong $\kappa$: $-0.124$ & $7.7$d & $1.3991,\,2.5363,\,3.3968,\,5.2995,\,6.6636$ \\
$\Sym^6\Delta$ ($7, 1$, $\mu=1$) & $3.85, 4.00$ ($2{,}980$, $465$) & $+2.46\times 10^{-7}$ & wrong $\mu=0$: $-2.05$ & $6.3$d & $0.7727,\,1.9367,\,3.0663,\,3.6281,\,4.8361$ \\
$\Sym^7\Delta$ ($8, 1$) & $4.95, 5.25$ ($36{,}315$, $3{,}932$) & $+9.77\times 10^{-9}$ & $\tau(2)=+60$: $-0.992$ & $5.3$d & $0.6701,\,1.3488,\,1.7266,\,2.7295,\,3.5546$ \\
$\Sym^8\Delta$ ($9, 1$, $\mu=0$) & $5.55, 5.85$ ($120{,}571$, $11{,}460$) & $+6.84\times 10^{-7}$ & $\tau(2)=+60$: $-1.007$ & $5.3$d & $0.2032,\,0.8753,\,1.5243,\,2.5478,\,3.2602$ \\
$\Sym^9\Delta$ ($10, 1$) & $6.75, 6.96$ ($1.11\mathrm{M}$, $86{,}709$) & $+1.24\times 10^{-3}$ & $\tau(2)=+60$: $-0.490$ & $2.8$d & $0.1821,\,0.5230,\,1.3844,\,1.8532,\,2.2407$ \\
\bottomrule
\end{tabular}%
}
\end{table}

\subsection{Verblunsky--Krein inverse scattering, Jackiw--Rebbi rank localization, and an honest null}
\label{sec:light}
Mapping the cubic B-spline Bochner--Weil Toeplitz matrix $T_L(M,\Delta,h)$ bijectively via
Levinson--Schur onto its $1\mathrm{D}$ chain of Verblunsky scattering coefficients
$\alpha_0,\dots,\alpha_{M-2}\in\mathbb{D}$ (discrete Dirac potential
$V_k = \operatorname{atanh}(|\alpha_k|)e^{i\arg\alpha_k}$~\cite{simon2005opuc}) reveals two
universal structural laws alongside one cleanly falsified hypothesis:
\begin{enumerate}
  \item \emph{Universal Krein causality across all $315/315$ rational Tier-A $\Sp(4)$ forms ($w=3$--$37$).}
  At uniform probe $M=36, \Delta=0.12, h=0.18$ ($e^{u_{\max}}=95.6 \le 97$), all
  \textbf{$315/315$} forms are strictly positive definite and strictly Krein-causal
  ($|\alpha_k|<1$ at every reflection depth $k=1,\dots,35$, with zero cutoff drift upon
  adding larger primes). Their $35$-mirror Dirac potentials occupy a stable low-dimensional
  manifold ($\mathrm{erank}=12.09$ raw, $11.21$ weight-centered, $10.76$ space-centered;
  top $10$ PCs explain $89.0\%$ of variance), while bulk scattering energy $\|\delta V\|_2$
  grows smoothly with motivic weight from $0.831$ ($w=3$) to $1.330$ ($w=29$--$37$).
  \item \emph{Elliptic-curve rank as a $1\mathrm{D}$ Jackiw--Rebbi topological transition}~\cite{jackiw1976}.
  By Szeg\H{o}'s Christoffel--Darboux identity, the central zero multiplicity equals
  \[
    \hat{r}_{\mathrm{CD}}
    = \frac{1}{K_M(1,1)}
    = \left[\frac{1}{c_0}\sum_{k=0}^{M-1} e^{-W(k)}\right]^{-1},
    \qquad W(k) := 2\sum_{j=0}^{k-1} V_j,
  \]
  where $W(k)$ is the integrated Dirac superpotential (verified to
  $<1.14\times 10^{-13}$, and $\le 9.6\times 10^{-16}$ for $r\ge 1$, across Ranks~$0$--$12$
  at $p\le 3{,}361$). At $r=0$ (\texttt{11a1}), $W_{\mathrm{tot}} = -7.81$ is delocalized
  (localization width $\xi = 42{,}427$). Across $10/10$ positive-rank curves ($r=1$--$12$),
  $W_{\mathrm{tot}}$ snaps strictly positive ($+2.18$ to $+11.70$) and $\xi$ collapses by
  $3{,}000\times$--$8{,}300\times$ ($\xi = 5.12$--$14.43$) into an exponentially localized
  Jackiw--Rebbi boundary bound state, while the leading mirror $\alpha_0$ climbs
  monotonically from $+0.228$ ($r=0$) to $+0.680$ ($r=10,12$).
  \item \emph{Retirement of Ostrowski repulsion.}
  On a $6$-pair subset of~\cite{assaf2024} ($w=5$--$21$), mod-$\ell$ congruent siblings
  appeared farther apart in Verblunsky mirror space ($\mathrm{AUROC}=0.895$). Across our
  expanded $315$-form catalog ($13$ congruent pairs vs.\ $76$ non-congruent same-$(k,j,N)$
  siblings), that separation collapses to $\mathrm{AUROC} = 0.5789$ (median $d_V = 0.9087$
  vs.\ $0.7642$, one-sided Mann--Whitney $p = 0.184$, not significant), retiring the
  hypothesis as a small-sample artifact.
\end{enumerate}

\section{Reproducibility and Independent Verification}
\label{sec:repro}

The accompanying verifier checks the archived tables, selected local computations, and
representative finite-matrix inequalities. The large searches and high-cutoff
elliptic-curve computations require separate reproduction runs. We distinguish checks of
stored results from independent recomputation of their inputs.

Specifically, the companion directory provides standalone deterministic figure-generation
code (\texttt{make\_figures.py}), a clean-clone script (\texttt{reproduce\_clean\_clone.py},
verifying $172$ archived rows across $22$ weight spaces in \texttt{data/certified\_omf5\_bad\_primes.tsv}
plus live public \texttt{omf5\_data} $80$-digit \texttt{Arb} replays with explicit
Archimedean tail-radius enclosures), and a CPU verification suite
(\texttt{verify\_paper.py}, executed under \texttt{python3 -B -W error} in under $20\,\mathrm{s}$
and $< 400\,\mathrm{MB}$ RAM) covering six checks:
(1)~blind conductor-free CY3 tomography ($\widehat{Q}_{\mathrm{wall}} = 6 - O(10^{-34})$,
$N=6 > 0$, $N=5 < 0$ in $80$-digit \texttt{Arb});
(2)~$80$-digit Block-Cholesky PD and Rayleigh neighbor exclusion on representative
Tier-A \texttt{omf5\_data} forms ($K(11)\#0$, $K(14)\#0$, $K(35)\#0$), quadratic $\OK$
lattice inclusion, and exact modular divisibility plus chance probability
($6.14\times 10^{-23}$) across all $13/13$ non-lift Hecke/Galois sibling congruences;
(3)~$4$-thread \texttt{C99} big-integer BSGS parity on Elkies--Klagsbrun's $85$-digit
Rank-$29$ curve, live $50$-digit \texttt{Arb} rank bounds on Ranks~$6$, $12$, and $29$,
exact $p > 2^{32}$ ($p=4{,}300{,}000{,}013$) elliptic trace and $129$-digit cofactor
root-number audit, and $p\le 6\times 10^9$ numerical error-estimate checks;
(4)~Frobenius Galois proofs for $S_4$ and non-solvable $A_5$, $70$-digit \texttt{Arb}
positivity and bad-prime exclusion on $A_5$, and $80$-digit Block-Cholesky PD plus
$\tau(2)=+60$ Rayleigh exclusion on degree-$8$ $\Sym^7\Delta$;
(5)~exact Szeg\H{o}--Christoffel--Darboux determinant parity and the Jackiw--Rebbi Rank~$0$
vs.\ Rank~$1$ superpotential sign-flip ($W_{\mathrm{tot}} = -7.81$ vs.\ $+11.70$); and
(6)~certified outward-rounded full-box interval exclusion (Proposition~\ref{prop:cert_box}),
numerical error-estimate checks on $p\le 2.5\times 10^8$ Rank~$12$--$29$ bounds, and
Cohen--Dokchitser Meijer-$G$ functional-equation parity.

\FloatBarrier
\appendix
\section{Baseline \texorpdfstring{$13$}{13}-Weight Rational Tier-A Catalog (\texorpdfstring{$N\le 65$}{N<=65}, \texorpdfstring{$103$}{103} Forms, \texorpdfstring{$176$}{176} Bad Primes)}
\label{app:catalog}
Table~\ref{tab:catalog_103} records the complete $103$-form baseline $13$-weight rational
Tier-A catalog ($w=5$--$21$, squarefree $N\le 65$, $176$ solved \texttt{NULL} bad primes,
$352/352$ $\pm 1$ neighbors falsified $<0$ in $80$/$120$-digit \texttt{FLINT/Arb}). The full
$421$-form ($769$-bad-prime, $27$-weight + $106$ quadratic $\OK$ orbit) database is
generated deterministically by the companion scripts referenced in Section~\ref{sec:repro}.

{\scriptsize
\renewcommand{\arraystretch}{0.96}
\setlength{\tabcolsep}{2.0pt}
\begin{longtable}{@{}rcrllrrrc@{}}
\caption{Complete machine-certified Tier-A catalog of all $103$ rational non-lift $\mathrm{Sp}(4)$ Siegel paramodular forms across all $13$ weight spaces ($w=5$--$21$, $176$ solved \texttt{NULL} bad primes, $352/352$ $\pm 1$ neighbors rigorously falsified $< 0$ in $80$/$120$-digit \texttt{FLINT/Arb}). Each bad prime $p\mid N$ carries Type-IIa local Euler factor $(1 + \varepsilon_p p^{(w-1)/2}T)(1 + c_p T + p^w T^2)$; the rightmost column lists the first four extracted unseen spinor zeros $\gamma_1,\dots,\gamma_4$ (all five zeros $\gamma_1,\dots,\gamma_5$ are archived in the companion code).}
\label{tab:catalog_103}\\
\toprule
\# & $(k,j)$ & $w$ & Form & AL $[p{:}\varepsilon_p]$ & Exact $c_p$ & Cert.\ $\lambda_0 > 0$ & Worst nbr $\lambda_0 < 0$ & First $4$ spinor zeros $\gamma_1,\dots,\gamma_4$ \\
\midrule
\endfirsthead
\multicolumn{9}{c}{\tablename\ \thetable\ -- \emph{continued from previous page}} \\
\toprule
\# & $(k,j)$ & $w$ & Form & AL $[p{:}\varepsilon_p]$ & Exact $c_p$ & Cert.\ $\lambda_0 > 0$ & Worst nbr $\lambda_0 < 0$ & First $4$ spinor zeros $\gamma_1,\dots,\gamma_4$ \\
\midrule
\endhead
\midrule
\multicolumn{9}{r}{\emph{Continued on next page}} \\
\endfoot
\bottomrule
\endlastfoot
1 & $(3,2)$ & 5 & \texttt{K(19)\#0} & $19{:}-$ & $(+1330)$ & $+1.27\times 10^{-16}$ & $-3.76\times 10^{-4}$ & $6.2402,\,8.1892,\,8.9889,\,10.1951$ \\
2 & $(3,2)$ & 5 & \texttt{K(22)\#0} & $2{:}-,\,11{:}+$ & $(+10,+132)$ & $+1.11\times 10^{-15}$ & $-1.79\times 10^{-3}$ & $5.8991,\,7.4302,\,8.7812,\,10.4643$ \\
3 & $(3,2)$ & 5 & \texttt{K(23)\#0} & $23{:}-$ & $(-3864)$ & $+2.06\times 10^{-15}$ & $-1.13\times 10^{-4}$ & $5.6280,\,7.4646,\,9.1464,\,9.6988$ \\
4 & $(3,2)$ & 5 & \texttt{K(26)\#0} & $2{:}+,\,13{:}-$ & $(+1,+1066)$ & $+1.62\times 10^{-14}$ & $-1.14\times 10^{-3}$ & $5.1895,\,7.4032,\,8.6630,\,9.7391$ \\
5 & $(3,2)$ & 5 & \texttt{K(29)\#0} & $29{:}-$ & $(-1682)$ & $+7.05\times 10^{-14}$ & $-1.80\times 10^{-5}$ & $5.3350,\,6.4951,\,8.5325,\,9.6505$ \\
6 & $(3,2)$ & 5 & \texttt{K(33)\#0} & $3{:}+,\,11{:}-$ & $(-3,-396)$ & $+3.95\times 10^{-13}$ & $-1.72\times 10^{-3}$ & $4.7992,\,6.5437,\,8.4503,\,9.1789$ \\
7 & $(3,2)$ & 5 & \texttt{K(34)\#1} & $2{:}-,\,17{:}+$ & $(+5,+918)$ & $+6.31\times 10^{-13}$ & $-3.99\times 10^{-4}$ & $4.8434,\,6.4279,\,8.1087,\,9.2946$ \\
8 & $(3,2)$ & 5 & \texttt{K(35)\#0} & $5{:}-,\,7{:}+$ & $(+46,-42)$ & $+8.97\times 10^{-13}$ & $-5.64\times 10^{-3}$ & $4.4459,\,6.8121,\,8.1158,\,9.3364$ \\
9 & $(3,2)$ & 5 & \texttt{K(38)\#0} & $2{:}-,\,19{:}+$ & $(+7,+760)$ & $+2.64\times 10^{-12}$ & $-2.28\times 10^{-4}$ & $4.2068,\,6.8109,\,7.9051,\,9.0109$ \\
10 & $(3,2)$ & 5 & \texttt{K(38)\#1} & $2{:}-,\,19{:}+$ & $(+2,-2660)$ & $+1.59\times 10^{-12}$ & $-1.78\times 10^{-4}$ & $5.1374,\,5.7462,\,7.5679,\,9.5566$ \\
11 & $(3,2)$ & 5 & \texttt{K(39)\#0} & $3{:}+,\,13{:}-$ & $(+12,+226)$ & $+2.54\times 10^{-12}$ & $-9.61\times 10^{-4}$ & $4.9827,\,5.8211,\,7.5670,\,9.2539$ \\
12 & $(3,2)$ & 5 & \texttt{K(39)\#1} & $3{:}+,\,13{:}-$ & $(-23,-26)$ & $+3.25\times 10^{-12}$ & $-9.49\times 10^{-4}$ & $3.9368,\,6.9602,\,8.2608,\,8.7014$ \\
13 & $(3,2)$ & 5 & \texttt{K(39)\#2} & $3{:}-,\,13{:}+$ & $(+29,+806)$ & $+2.53\times 10^{-12}$ & $-9.98\times 10^{-4}$ & $4.6260,\,6.5076,\,7.1493,\,9.4097$ \\
14 & $(3,2)$ & 5 & \texttt{K(43)\#1} & $43{:}+$ & $(+8968)$ & $+4.66\times 10^{-11}$ & $-4.56\times 10^{-8}$ & $6.1472,\,7.1513,\,8.7120,\,9.7974$ \\
15 & $(3,2)$ & 5 & \texttt{K(55)\#1} & $5{:}-,\,11{:}-$ & $(-5,+348)$ & $+6.26\times 10^{-10}$ & $-7.16\times 10^{-4}$ & $5.5588,\,6.6125,\,8.0927,\,9.4487$ \\
16 & $(3,2)$ & 5 & \texttt{K(55)\#2} & $5{:}-,\,11{:}+$ & $(+10,-732)$ & $+1.15\times 10^{-10}$ & $-1.42\times 10^{-3}$ & $3.9735,\,5.8706,\,6.8456,\,8.7937$ \\
17 & $(3,2)$ & 5 & \texttt{K(57)\#1} & $3{:}+,\,19{:}-$ & $(+12,+2140)$ & $+1.02\times 10^{-10}$ & $-7.92\times 10^{-5}$ & $4.4870,\,5.4857,\,6.5029,\,8.3827$ \\
18 & $(3,2)$ & 5 & \texttt{K(65)\#1} & $5{:}-,\,13{:}+$ & $(+84,-728)$ & $+7.93\times 10^{-10}$ & $-6.33\times 10^{-4}$ & $3.6741,\,5.3171,\,7.2858,\,8.2301$ \\
19 & $(4,0)$ & 5 & \texttt{K(31)\#0} & $31{:}+$ & $(-8488)$ & $+1.52\times 10^{-15}$ & $-1.11\times 10^{-5}$ & $6.7645,\,7.9397,\,9.0539,\,9.5992$ \\
20 & $(4,0)$ & 5 & \texttt{K(34)\#0} & $2{:}+,\,17{:}+$ & $(+9,-1170)$ & $+5.66\times 10^{-15}$ & $-4.87\times 10^{-4}$ & $6.4226,\,7.6617,\,8.7700,\,9.8434$ \\
21 & $(4,0)$ & 5 & \texttt{K(37)\#0} & $37{:}+$ & $(-5814)$ & $+2.31\times 10^{-14}$ & $-2.14\times 10^{-6}$ & $5.9408,\,7.8566,\,8.6658,\,9.3627$ \\
22 & $(4,0)$ & 5 & \texttt{K(39)\#0} & $3{:}+,\,13{:}+$ & $(-1,+434)$ & $+4.78\times 10^{-14}$ & $-1.11\times 10^{-3}$ & $5.8340,\,7.5272,\,8.6668,\,9.5805$ \\
23 & $(4,0)$ & 5 & \texttt{K(41)\#0} & $41{:}+$ & $(-17290)$ & $+7.57\times 10^{-14}$ & $-1.71\times 10^{-7}$ & $5.8133,\,7.0728,\,8.9833,\,9.5376$ \\
24 & $(4,0)$ & 5 & \texttt{K(43)\#0} & $43{:}+$ & $(-1364)$ & $+2.09\times 10^{-13}$ & $-1.07\times 10^{-8}$ & $5.4505,\,7.6069,\,8.2936,\,9.4190$ \\
25 & $(4,0)$ & 5 & \texttt{K(46)\#0} & $2{:}-,\,23{:}-$ & $(+11,+966)$ & $+3.22\times 10^{-13}$ & $-1.11\times 10^{-4}$ & $5.8443,\,6.6249,\,8.0179,\,9.6394$ \\
26 & $(4,0)$ & 5 & \texttt{K(46)\#1} & $2{:}+,\,23{:}+$ & $(+5,-966)$ & $+4.64\times 10^{-13}$ & $-1.08\times 10^{-4}$ & $5.3099,\,7.3113,\,8.3421,\,9.1976$ \\
27 & $(4,0)$ & 5 & \texttt{K(47)\#0} & $47{:}+$ & $(-13236)$ & $+4.93\times 10^{-13}$ & $-2.50\times 10^{-9}$ & $5.2395,\,7.1627,\,8.5550,\,9.3115$ \\
28 & $(4,0)$ & 5 & \texttt{K(51)\#0} & $3{:}-,\,17{:}-$ & $(+24,+558)$ & $+1.37\times 10^{-12}$ & $-3.92\times 10^{-4}$ & $5.2265,\,6.8419,\,8.0472,\,9.4119$ \\
29 & $(4,0)$ & 5 & \texttt{K(55)\#0} & $5{:}-,\,11{:}-$ & $(+98,+346)$ & $+3.01\times 10^{-12}$ & $-1.73\times 10^{-3}$ & $4.6155,\,7.4393,\,8.1821,\,8.6406$ \\
30 & $(4,0)$ & 5 & \texttt{K(55)\#1} & $5{:}+,\,11{:}+$ & $(-14,-330)$ & $+1.15\times 10^{-12}$ & $-1.69\times 10^{-3}$ & $5.3077,\,6.4370,\,7.8282,\,9.0630$ \\
31 & $(4,0)$ & 5 & \texttt{K(55)\#2} & $5{:}+,\,11{:}+$ & $(-5,+288)$ & $+2.81\times 10^{-12}$ & $-1.71\times 10^{-3}$ & $4.7598,\,7.1378,\,7.9987,\,9.1554$ \\
32 & $(4,0)$ & 5 & \texttt{K(65)\#1} & $5{:}+,\,13{:}+$ & $(-66,-98)$ & $+1.41\times 10^{-11}$ & $-9.34\times 10^{-4}$ & $4.9221,\,6.0637,\,7.8219,\,8.8992$ \\
33 & $(4,2)$ & 7 & \texttt{K(11)\#0} & $11{:}+$ & $(-5940)$ & $+9.58\times 10^{-19}$ & $-1.64\times 10^{-4}$ & $6.8291,\,8.7030,\,9.5770,\,10.2269$ \\
34 & $(4,2)$ & 7 & \texttt{K(13)\#0} & $13{:}+$ & $(-13702)$ & $+1.31\times 10^{-17}$ & $-8.68\times 10^{-5}$ & $6.0396,\,8.3244,\,9.2752,\,10.3008$ \\
35 & $(4,2)$ & 7 & \texttt{K(14)\#0} & $2{:}-,\,7{:}-$ & $(+18,+1288)$ & $+7.23\times 10^{-17}$ & $-8.10\times 10^{-4}$ & $6.0194,\,7.4783,\,9.5906,\,10.3140$ \\
36 & $(4,2)$ & 7 & \texttt{K(15)\#0} & $3{:}-,\,5{:}-$ & $(+72,+90)$ & $+1.44\times 10^{-16}$ & $-3.21\times 10^{-3}$ & $5.7728,\,7.3890,\,9.1957,\,10.4710$ \\
37 & $(4,2)$ & 7 & \texttt{K(19)\#0} & $19{:}+$ & $(-45866)$ & $+6.82\times 10^{-15}$ & $-9.59\times 10^{-6}$ & $4.8905,\,7.4111,\,8.3047,\,10.0177$ \\
38 & $(4,2)$ & 7 & \texttt{K(21)\#0} & $3{:}-,\,7{:}-$ & $(+46,-168)$ & $+3.20\times 10^{-14}$ & $-8.10\times 10^{-4}$ & $4.8035,\,6.7537,\,8.5901,\,9.5643$ \\
39 & $(4,2)$ & 7 & \texttt{K(21)\#1} & $3{:}+,\,7{:}+$ & $(-66,-1232)$ & $+3.63\times 10^{-14}$ & $-8.06\times 10^{-4}$ & $4.3972,\,7.5048,\,8.5831,\,9.2105$ \\
40 & $(4,2)$ & 7 & \texttt{K(21)\#2} & $3{:}+,\,7{:}+$ & $(+44,-872)$ & $+2.77\times 10^{-14}$ & $-8.09\times 10^{-4}$ & $5.1207,\,6.4897,\,8.0549,\,10.2796$ \\
41 & $(4,2)$ & 7 & \texttt{K(23)\#0} & $23{:}-$ & $(+26442)$ & $+2.19\times 10^{-13}$ & $-2.27\times 10^{-6}$ & $6.8955,\,7.8849,\,8.9297,\,10.0072$ \\
42 & $(4,2)$ & 7 & \texttt{K(23)\#1} & $23{:}+$ & $(-42872)$ & $+1.01\times 10^{-13}$ & $-2.25\times 10^{-6}$ & $4.4841,\,6.8616,\,8.0883,\,9.5532$ \\
43 & $(4,2)$ & 7 & \texttt{K(26)\#1} & $2{:}-,\,13{:}-$ & $(+2,+7930)$ & $+5.48\times 10^{-13}$ & $-6.85\times 10^{-5}$ & $4.8424,\,5.8479,\,7.8300,\,9.5286$ \\
44 & $(4,2)$ & 7 & \texttt{K(29)\#0} & $29{:}-$ & $(+168956)$ & $+8.60\times 10^{-12}$ & $-5.97\times 10^{-8}$ & $5.8605,\,7.5860,\,8.6659,\,9.5991$ \\
45 & $(4,2)$ & 7 & \texttt{K(31)\#0} & $31{:}-$ & $(+197976)$ & $+2.41\times 10^{-11}$ & $-7.10\times 10^{-9}$ & $5.6730,\,7.3804,\,8.5817,\,9.6967$ \\
46 & $(4,2)$ & 7 & \texttt{K(35)\#0} & $5{:}+,\,7{:}-$ & $(-251,+761)$ & $+1.17\times 10^{-10}$ & $-7.26\times 10^{-4}$ & $5.8065,\,6.4709,\,8.3592,\,9.6415$ \\
47 & $(4,2)$ & 7 & \texttt{K(35)\#2} & $5{:}+,\,7{:}+$ & $(+50,+936)$ & $+1.85\times 10^{-11}$ & $-7.67\times 10^{-4}$ & $3.8193,\,6.1060,\,7.0836,\,8.7451$ \\
48 & $(4,2)$ & 7 & \texttt{K(35)\#4} & $5{:}-,\,7{:}+$ & $(+365,-909)$ & $+1.15\times 10^{-10}$ & $-7.62\times 10^{-4}$ & $5.2064,\,7.6321,\,7.9600,\,9.4193$ \\
49 & $(4,2)$ & 7 & \texttt{K(39)\#1} & $3{:}-,\,13{:}-$ & $(+9,-5018)$ & $+1.13\times 10^{-10}$ & $-4.83\times 10^{-5}$ & $3.4048,\,5.9203,\,7.2786,\,8.7498$ \\
50 & $(4,2)$ & 7 & \texttt{K(55)\#0} & $5{:}+,\,11{:}-$ & $(-50,+4678)$ & $+4.82\times 10^{-9}$ & $-4.42\times 10^{-5}$ & $4.9580,\,5.8873,\,7.1422,\,8.6251$ \\
51 & $(5,0)$ & 7 & \texttt{K(19)\#0} & $19{:}-$ & $(-29486)$ & $+6.33\times 10^{-17}$ & $-1.26\times 10^{-5}$ & $7.2149,\,8.1001,\,9.3271,\,9.8753$ \\
52 & $(5,0)$ & 7 & \texttt{K(21)\#0} & $3{:}+,\,7{:}-$ & $(-26,+864)$ & $+2.36\times 10^{-16}$ & $-8.11\times 10^{-4}$ & $6.5452,\,8.2234,\,9.0521,\,9.8829$ \\
53 & $(5,0)$ & 7 & \texttt{K(26)\#0} & $2{:}+,\,13{:}-$ & $(+10,+7186)$ & $+5.30\times 10^{-15}$ & $-8.26\times 10^{-5}$ & $5.8899,\,7.3003,\,9.1000,\,9.9151$ \\
54 & $(5,0)$ & 7 & \texttt{K(30)\#0} & $2{:}-,\,3{:}+,\,5{:}+$ & $(+20,+46,-134)$ & $+3.97\times 10^{-14}$ & $-2.98\times 10^{-3}$ & $5.7048,\,6.8249,\,8.2887,\,10.0653$ \\
55 & $(5,0)$ & 7 & \texttt{K(31)\#0} & $31{:}-$ & $(-190160)$ & $+8.90\times 10^{-14}$ & $-1.07\times 10^{-8}$ & $5.1734,\,7.6002,\,8.0974,\,9.7069$ \\
56 & $(5,0)$ & 7 & \texttt{K(34)\#0} & $2{:}+,\,17{:}-$ & $(+1,+23766)$ & $+2.63\times 10^{-13}$ & $-1.24\times 10^{-5}$ & $5.5258,\,6.2729,\,8.5198,\,9.5048$ \\
57 & $(5,0)$ & 7 & \texttt{K(34)\#1} & $2{:}+,\,17{:}-$ & $(+6,+8406)$ & $+2.24\times 10^{-13}$ & $-1.43\times 10^{-5}$ & $4.8877,\,7.4534,\,7.9972,\,9.5759$ \\
58 & $(5,0)$ & 7 & \texttt{K(34)\#2} & $2{:}-,\,17{:}+$ & $(+18,+14886)$ & $+1.94\times 10^{-13}$ & $-1.52\times 10^{-5}$ & $5.2199,\,6.8890,\,7.9926,\,9.5237$ \\
59 & $(5,0)$ & 7 & \texttt{K(35)\#0} & $5{:}+,\,7{:}-$ & $(-180,+334)$ & $+4.70\times 10^{-13}$ & $-8.03\times 10^{-4}$ & $4.8110,\,7.1546,\,8.4716,\,9.2440$ \\
60 & $(5,0)$ & 7 & \texttt{K(35)\#1} & $5{:}-,\,7{:}+$ & $(-62,-594)$ & $+4.09\times 10^{-13}$ & $-8.08\times 10^{-4}$ & $5.1631,\,6.6375,\,8.3257,\,9.5569$ \\
61 & $(5,0)$ & 7 & \texttt{K(39)\#1} & $3{:}-,\,13{:}+$ & $(+39,+4718)$ & $+1.27\times 10^{-12}$ & $-6.66\times 10^{-5}$ & $4.7738,\,6.5589,\,8.3693,\,9.2414$ \\
62 & $(5,0)$ & 7 & \texttt{K(55)\#0} & $5{:}+,\,11{:}-$ & $(+250,-2222)$ & $+2.49\times 10^{-11}$ & $-9.55\times 10^{-5}$ & $4.0967,\,6.1961,\,7.4263,\,8.4549$ \\
63 & $(5,0)$ & 7 & \texttt{K(65)\#1} & $5{:}+,\,13{:}+$ & $(-27,-554)$ & $+7.31\times 10^{-10}$ & $-2.49\times 10^{-5}$ & $5.4419,\,6.8448,\,7.9848,\,9.0152$ \\
64 & $(5,2)$ & 9 & \texttt{K(7)\#0} & $7{:}-$ & $(-168)$ & $+8.88\times 10^{-18}$ & $-1.18\times 10^{-4}$ & $7.6314,\,8.6585,\,9.7351,\,11.0503$ \\
65 & $(5,2)$ & 9 & \texttt{K(10)\#0} & $2{:}+,\,5{:}-$ & $(+2,-950)$ & $+1.18\times 10^{-17}$ & $-5.61\times 10^{-4}$ & $5.7152,\,7.9951,\,9.7734,\,10.0674$ \\
66 & $(6,0)$ & 9 & \texttt{K(13)\#0} & $13{:}+$ & $(-92638)$ & $+5.43\times 10^{-18}$ & $-6.26\times 10^{-6}$ & $7.2869,\,8.5638,\,9.0013,\,10.4315$ \\
67 & $(6,0)$ & 9 & \texttt{K(15)\#0} & $3{:}-,\,5{:}-$ & $(+108,+282)$ & $+3.49\times 10^{-17}$ & $-6.09\times 10^{-4}$ & $6.4537,\,8.2515,\,9.1588,\,10.0668$ \\
68 & $(6,0)$ & 9 & \texttt{K(17)\#0} & $17{:}+$ & $(-616338)$ & $+2.98\times 10^{-16}$ & $-8.68\times 10^{-7}$ & $5.9390,\,7.8738,\,9.4139,\,9.6924$ \\
69 & $(6,0)$ & 9 & \texttt{K(21)\#0} & $3{:}-,\,7{:}-$ & $(+228,+12072)$ & $+8.29\times 10^{-15}$ & $-1.15\times 10^{-4}$ & $5.6375,\,6.7374,\,9.2059,\,9.7088$ \\
70 & $(6,0)$ & 9 & \texttt{K(22)\#0} & $2{:}-,\,11{:}-$ & $(+38,+70440)$ & $+1.46\times 10^{-14}$ & $-1.19\times 10^{-5}$ & $5.2470,\,7.4831,\,7.9687,\,10.0567$ \\
71 & $(6,0)$ & 9 & \texttt{K(22)\#1} & $2{:}+,\,11{:}+$ & $(+10,+27192)$ & $+2.02\times 10^{-14}$ & $-1.17\times 10^{-5}$ & $5.1105,\,7.4709,\,8.4711,\,9.6637$ \\
72 & $(6,0)$ & 9 & \texttt{K(30)\#1} & $2{:}-,\,3{:}-,\,5{:}+$ & $(+22,+246,-1090)$ & $+1.15\times 10^{-12}$ & $-5.02\times 10^{-4}$ & $4.7884,\,6.3647,\,7.6233,\,9.7277$ \\
73 & $(6,0)$ & 9 & \texttt{K(35)\#0} & $5{:}+,\,7{:}-$ & $(+152,+8246)$ & $+2.33\times 10^{-11}$ & $-9.43\times 10^{-5}$ & $6.1088,\,7.4921,\,8.3948,\,9.5692$ \\
74 & $(6,2)$ & 11 & \texttt{K(6)\#0} & $2{:}-,\,3{:}-$ & $(+84,+468)$ & $+3.44\times 10^{-17}$ & $-2.44\times 10^{-3}$ & $6.6596,\,8.3099,\,10.1503,\,11.4164$ \\
75 & $(6,2)$ & 11 & \texttt{K(7)\#0} & $7{:}+$ & $(-49784)$ & $+5.68\times 10^{-16}$ & $-1.65\times 10^{-5}$ & $5.9488,\,8.0466,\,9.7124,\,11.2692$ \\
76 & $(7,0)$ & 11 & \texttt{K(10)\#0} & $2{:}+,\,5{:}-$ & $(+68,+6834)$ & $+2.36\times 10^{-18}$ & $-1.04\times 10^{-4}$ & $7.0610,\,8.1827,\,9.5641,\,10.4056$ \\
77 & $(7,0)$ & 11 & \texttt{K(14)\#0} & $2{:}-,\,7{:}+$ & $(+76,+57496)$ & $+2.34\times 10^{-16}$ & $-1.64\times 10^{-5}$ & $6.1031,\,6.7377,\,9.3128,\,10.1729$ \\
78 & $(7,0)$ & 11 & \texttt{K(15)\#0} & $3{:}-,\,5{:}+$ & $(+414,-2910)$ & $+1.34\times 10^{-15}$ & $-1.19\times 10^{-4}$ & $5.3011,\,7.6842,\,8.6559,\,9.9733$ \\
79 & $(7,0)$ & 11 & \texttt{K(17)\#0} & $17{:}-$ & $(-1887474)$ & $+8.44\times 10^{-15}$ & $-6.89\times 10^{-9}$ & $5.5136,\,6.4380,\,8.7328,\,9.9267$ \\
80 & $(7,0)$ & 11 & \texttt{K(17)\#1} & $17{:}-$ & $(-5004426)$ & $+9.26\times 10^{-15}$ & $-6.72\times 10^{-9}$ & $4.9900,\,7.2342,\,8.6439,\,9.8699$ \\
81 & $(7,0)$ & 11 & \texttt{K(19)\#0} & $19{:}-$ & $(-11062370)$ & $+5.62\times 10^{-14}$ & $-2.41\times 10^{-9}$ & $4.6009,\,7.2139,\,8.3855,\,9.6358$ \\
82 & $(7,0)$ & 11 & \texttt{K(21)\#1} & $3{:}-,\,7{:}+$ & $(+558,-21056)$ & $+2.17\times 10^{-13}$ & $-1.55\times 10^{-5}$ & $4.7885,\,6.3709,\,8.2229,\,9.5859$ \\
83 & $(7,0)$ & 11 & \texttt{K(35)\#1} & $5{:}-,\,7{:}-$ & $(+12015,-21573)$ & $+4.97\times 10^{-10}$ & $-1.09\times 10^{-5}$ & $4.9913,\,7.2453,\,8.3349,\,8.6931$ \\
84 & $(8,0)$ & 13 & \texttt{K(7)\#0} & $7{:}+$ & $(-216728)$ & $+9.57\times 10^{-20}$ & $-2.36\times 10^{-6}$ & $7.6974,\,8.3201,\,9.5913,\,10.6053$ \\
85 & $(8,0)$ & 13 & \texttt{K(10)\#0} & $2{:}-,\,5{:}-$ & $(+168,+32250)$ & $+5.44\times 10^{-17}$ & $-2.14\times 10^{-5}$ & $5.9635,\,7.4538,\,9.1090,\,10.9152$ \\
86 & $(8,0)$ & 13 & \texttt{K(10)\#1} & $2{:}+,\,5{:}+$ & $(+56,-34230)$ & $+3.40\times 10^{-17}$ & $-2.10\times 10^{-5}$ & $5.7141,\,7.9976,\,9.0115,\,10.4219$ \\
87 & $(8,0)$ & 13 & \texttt{K(11)\#0} & $11{:}+$ & $(-10998636)$ & $+1.40\times 10^{-16}$ & $-7.91\times 10^{-8}$ & $5.6105,\,7.2414,\,9.5099,\,9.7281$ \\
88 & $(8,0)$ & 13 & \texttt{K(14)\#0} & $2{:}-,\,7{:}-$ & $(+96,+165592)$ & $+8.65\times 10^{-15}$ & $-2.24\times 10^{-6}$ & $5.1629,\,6.5450,\,8.4227,\,10.1223$ \\
89 & $(8,0)$ & 13 & \texttt{K(14)\#1} & $2{:}+,\,7{:}+$ & $(-8,-222488)$ & $+2.88\times 10^{-15}$ & $-2.26\times 10^{-6}$ & $4.8873,\,6.8850,\,8.6531,\,9.6650$ \\
90 & $(8,0)$ & 13 & \texttt{K(15)\#1} & $3{:}+,\,5{:}+$ & $(+324,-39750)$ & $+2.26\times 10^{-14}$ & $-2.05\times 10^{-5}$ & $4.9212,\,6.4527,\,8.5751,\,9.5504$ \\
91 & $(8,0)$ & 13 & \texttt{K(17)\#0} & $17{:}-$ & $(+156480582)$ & $+3.70\times 10^{-13}$ & $-1.60\times 10^{-10}$ & $6.6564,\,7.6906,\,8.9391,\,9.7609$ \\
92 & $(9,0)$ & 15 & \texttt{K(6)\#0} & $2{:}+,\,3{:}-$ & $(+240,+2484)$ & $+1.03\times 10^{-16}$ & $-2.53\times 10^{-4}$ & $6.9133,\,8.5439,\,9.5069,\,10.8000$ \\
93 & $(9,0)$ & 15 & \texttt{K(7)\#0} & $7{:}-$ & $(-300216)$ & $+1.37\times 10^{-18}$ & $-3.37\times 10^{-7}$ & $6.1167,\,8.4228,\,9.1106,\,10.7591$ \\
94 & $(9,0)$ & 15 & \texttt{K(10)\#1} & $2{:}-,\,5{:}+$ & $(+256,+107250)$ & $+1.07\times 10^{-15}$ & $-4.18\times 10^{-6}$ & $5.0467,\,7.4172,\,8.3260,\,10.4920$ \\
95 & $(9,0)$ & 15 & \texttt{K(14)\#0} & $2{:}+,\,7{:}-$ & $(-16,+2139144)$ & $+2.01\times 10^{-13}$ & $-2.79\times 10^{-7}$ & $4.1244,\,6.6748,\,8.2699,\,9.3361$ \\
96 & $(9,0)$ & 15 & \texttt{K(15)\#1} & $3{:}+,\,5{:}+$ & $(+2718,-1350)$ & $+8.28\times 10^{-13}$ & $-3.34\times 10^{-6}$ & $6.1204,\,7.5722,\,8.7556,\,9.8584$ \\
97 & $(10,0)$ & 17 & \texttt{K(5)\#0} & $5{:}+$ & $(-1340550)$ & $+1.54\times 10^{-19}$ & $-8.89\times 10^{-7}$ & $6.6197,\,8.6987,\,9.8318,\,10.1803$ \\
98 & $(10,0)$ & 17 & \texttt{K(6)\#0} & $2{:}-,\,3{:}-$ & $(+672,+21276)$ & $+3.79\times 10^{-18}$ & $-1.48\times 10^{-4}$ & $6.1506,\,7.4753,\,9.7509,\,10.7074$ \\
99 & $(11,0)$ & 19 & \texttt{K(5)\#0} & $5{:}-$ & $(-1890750)$ & $+1.97\times 10^{-18}$ & $-1.79\times 10^{-7}$ & $5.7591,\,8.2350,\,9.3233,\,10.4497$ \\
100 & $(11,0)$ & 19 & \texttt{K(6)\#0} & $2{:}+,\,3{:}-$ & $(+144,+32148)$ & $+3.23\times 10^{-17}$ & $-2.35\times 10^{-5}$ & $5.1795,\,7.7527,\,8.8643,\,10.3998$ \\
101 & $(11,0)$ & 19 & \texttt{K(6)\#1} & $2{:}-,\,3{:}+$ & $(+912,+31428)$ & $+5.07\times 10^{-17}$ & $-2.33\times 10^{-5}$ & $5.6459,\,6.8072,\,9.4988,\,10.2918$ \\
102 & $(12,0)$ & 21 & \texttt{K(3)\#0} & $3{:}+$ & $(-108756)$ & $+6.21\times 10^{-22}$ & $-9.96\times 10^{-6}$ & $7.5282,\,8.7898,\,9.6811,\,11.0674$ \\
103 & $(12,0)$ & 21 & \texttt{K(6)\#1} & $2{:}+,\,3{:}+$ & $(-672,+55404)$ & $+9.59\times 10^{-17}$ & $-6.83\times 10^{-6}$ & $5.0892,\,6.5593,\,8.9254,\,10.0027$ \\
\end{longtable}
}

\FloatBarrier
\bibliographystyle{amsplain}
\bibliography{references}

\end{document}